\documentclass[11pt]{article}
\usepackage{qrs-paper}
\newtheorem{theorem}{Theorem}
\usepackage{longtable,booktabs,array,calc,xurl,tikz}
\allowdisplaybreaks[2]
\definecolor{accent}{RGB}{8,100,100}
\definecolor{warm}{RGB}{165,75,25}
\definecolor{light}{RGB}{230,244,243}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\kicker}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\front}[2]{\clearpage\pdfbookmark[1]{#1}{#2}\section*{#1}}
\newcommand{\pg}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\isec}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\tocitem}[2]{\noindent\hyperref[#1]{\makebox[2em][l]{\ref*{#1}}\textbf{#2}\dotfill\pageref*{#1}}\par}

\hypersetup{pdftitle={The terminal size of the random greedy sum-free process on an even cyclic group},pdfauthor={CHAN TIN PING},bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,bookmarksdepth=2}
\title{The terminal size of the random greedy\\sum-free process on an even cyclic group}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and contributed to its conceptual framework, particularly the reformulation of random systems and the formulation of queries at appropriate levels of precision. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, formalized the results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .55em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\pdfbookmark[1]{Theorem 1. Bennett's sum-free prediction}{main}
\begin{abstract}
Start with the empty set in \(\mathbb Z_{2n}\) and repeatedly add a uniformly chosen residue that preserves sum-freeness. We prove that the terminal size divided by \(\sqrt{n\log n}\) converges in probability to \(\sqrt{2/3}\), as conjectured by Bennett. A trace estimate for the evolving conflict graph controls the drift of local counts until the process reaches the predicted leading term. Many choices are still available then. We bound the expected number of further selections by testing potential blockers in time order and controlling repeated visits to the same residue. The limit theorem for the original process is formalized in Lean~4.
\end{abstract}
\kicker{HOW LARGE IS A TYPICAL MAXIMAL SET?}
A set \(S\subseteq\mathbb Z_{2n}\) is \emph{sum-free} if it contains no solution of \(a+b=c\), with repeated entries allowed. Thus \(0\) is forbidden from the outset, and choosing \(a\) also rules out \(2a\). The odd residues form a sum-free set of size \(n\). No larger one exists, since \(a+S\) and \(S\) are disjoint for each \(a\in S\).

A greedy construction can stop much earlier. Modulo \(12\), the choices \(1,3,8\) already leave no admissible residue. Every residue outside \(\{1,3,8\}\) is a sum or difference of two members. Yet after \(1,3,5\) one can continue to all six odd residues.

Start at \(S_0=\varnothing\). Given \(S_i\), choose uniformly from
\[
 Q_i=\{x\notin S_i:S_i\cup\{x\}\text{ is sum-free}\}.
\]
If \(Q_i\) is empty, stop and write \(S_*=S_i\). All logarithms are natural.
\begin{theorem}[Bennett's sum-free prediction {\cite[Conjecture~4]{Bennett}}]\label{th:main}
For every fixed \(\epsilon>0\), as \(n\to\infty\),
\[
 \Pr\!\left(\left|\frac{|S_*|}{\sqrt{n\log n}}-\sqrt{2/3}\right|\ge\epsilon\right)
 \longrightarrow0.
\]
\end{theorem}
\noindent Bennett proved that \(|S_*|\ge\tfrac16\sqrt{n\log n}\) with high probability \cite[Theorem~3]{Bennett}. Theorem~\ref{th:main} gives both sides with the same leading constant. It settles the even cyclic case of his conjecture. His general prediction for hypergraphs is a separate question.

\front{Where the constant comes from}{constant}
Write \(N=2n\), \(L=\log N\) and \(q_i=|Q_i|\). Given two admissible residues \(x,y\), a previously chosen \(s\) can prevent us from taking both in three ways,
\[
              x+y=s,\qquad x-y=s,\qquad y-x=s.
\]
For a fixed \(x\), these equations give up to three neighbors per \(s\) in a graph of conflicts on \(Q_i\). There are also the few conflicts caused by doubling.

\lead{A prediction.}
If each of the \(3i\) potential neighbors were available with probability \(q_i/N\), the next choice would remove about \(1+3i q_i/N\) residues, including itself. While the second term dominates, integrating \(q'(i)/q(i)=-3i/N\) gives Bennett's trajectory \cite[\S3]{Bennett}
\[
             q_i\approx Np_i,\qquad p_i=\exp(-3i^2/(2N)).
\]
Bennett's stopping rule compares this supply with the number already chosen. Equating \(Np_i\) and \(i\) gives \(3i^2/(2N)=\log(N/i)\). At \(i\) of order \(\sqrt{NL}\) the right side is \(\tfrac12L+O(\log L)\). Thus
\[
       i\sim\sqrt{NL/3}\sim\sqrt{2/3}\,\sqrt{n\log n}.
\]
This calculation predicts a scale. It leaves open both how far the trajectory holds and how many further choices the remaining supply permits.

\lead{Why opposite residues matter.}
The equations \(x+b=c\) and \(-x+c=b\) use the same pair \(\{b,c\}\). For \(x\ne0,n\), the two residues \(x,-x\) have order \(N\) common pairs in their links. The general lower bound of Bennett and Bohman \cite[Theorem~1.1]{BB} assumes a regular uniform hypergraph and a power saving in this overlap. Even the three-element part here fails that overlap condition. In fact Bennett \cite[\S3 and the final section]{Bennett} predicts the joint availability scale \(p_i^{4/3}\) and shows that the process selects polynomially many opposite pairs. We keep track of the two signs together.

Bennett and Priestley \cite[Theorem~1.10 and \S1.1.1]{BP} allow some highly correlated pairs and discuss an order-of-magnitude lower bound here. We treat the self-opposite \(n\) separately. Its difference pairs \(\{b,b+n\}\) occur twice as \(b\) varies, so it lies in \(2n+O(1)\) distinct three-element Schur sets, compared with \(3n+O(1)\) at an ordinary nonzero residue. We do not use a uniform degree assumption at this vertex.

\lead{A different source of the same order.}
Balogh, Morris and Samotij \cite[Theorem~1.1]{BMS} start with a set sampled independently at density \(p\). For fixed \(C>1/3\) and \(p^2n=C\log n\), its odd elements form its unique largest sum-free subset with high probability. The order \(\sqrt{n\log n}\) appears there too. Here the random choices themselves depend on all earlier exclusions.

\front{Two estimates that meet before termination}{strategy}
Choose \(r\) with \(\log L=o(r)\) and \(r=o(L)\) and stop tracking the trajectory at
\[
 j=\left\lfloor\sqrt{\tfrac{2N}{3}(L/2-r)}\right\rfloor
      \sim\sqrt{NL/3}.
\]
The proof specifies \(r\) in Section~5. At this step \(Np_j\sim\sqrt N\,e^r\), much larger than \(j\). This gap is useful. The remaining graph is dense enough locally to average out errors and sparse enough for a search from a random residue to see few repetitions.

\kicker{REACHING THE CUTOFF}
For a residue \(x\), a link pair is a pair of distinct other residues that form a Schur triple with \(x\). Count pairs with one chosen and one admissible endpoint, and pairs with both endpoints admissible. Divide the counts by \(q_i\) and \(q_i^2\), respectively. The common rate of loss then cancels in the drift. The main error in the first count depends on the difference between the average error over neighbors of \(x\) and the global average.

A worst-case estimate of this difference can amplify errors by \(\exp(O(L))\). We instead count closed walks of even length in the conflict graph. After normalization the main contribution is one, already accounted for by the almost constant row sums. Every other pattern loses a power of \(N\) that pays for counting the patterns. This bounds averaging on mean-zero vectors on most steps. The resulting amplification is only \(\exp(O(\sqrt L))\). We first improve the accuracy on an interval already under control, then extend that interval a little. Iterating gives \(q_j\sim Np_j\) with high probability.

\kicker{BOUNDING THE CONTINUATION}
Give each remaining residue a random arrival time. A single earlier accepted neighbor blocks a choice. A triple can block it only if \emph{both} other residues are accepted earlier. To decide whether a pair \(y,z\) blocks \(x\), inspect the two lists of potential blockers in one time order.
\begin{center}
\begin{tikzpicture}[x=.89cm,y=.65cm,font=\small]
\fill[light] (0,-.38) rectangle (4,1.38);
\foreach \y/\k/\a in {1/y/7,0/z/10}{
 \node[left] at (-.08,\y) {\(\k\)};
 \draw[black!35,->] (0,\y)--(11,\y);
 \draw[linkink,thick] (\a,\y-.15)--(\a,\y+.15);
 \node[above,linkink] at (\a,\y+.1) {\(\k\) arrives};
}
\foreach \x/\y in {1/1,2.6/0}{\draw[accent,thick,fill=white] (\x,\y) circle (2.5pt);}
\foreach \x/\y in {5.3/1,6.1/0,8.1/0}{\fill[black!35] (\x,\y) circle (2pt);}
\fill[warm] (4,1) circle (3pt);
\draw[warm,dashed] (4,1)--(4,-.32);
\node[warm,below] at (4,-.28) {first successful blocker};
\end{tikzpicture}
\end{center}
{\small\noindent\textbf{Figure 1.} The first two tests fail. The third blocks \(y\), so the pair cannot block \(x\). All later tests in both lists can be skipped. Times for pairs are the later of their two arrivals.\par}

This ordering forces both lists to survive until the next test, subject to their arrival times. The extra survival factor bounds the depth of the search. Using independent copies until a repeated residue or an exceptional constraint appears gives a typical acceptance bound of order \(\log(1+d)/d\), where \(d=3jp_j\). Multiplying by \(Np_j\) gives order \(Nr/j=o(j)\).

\front{Guide to the proof}{guide}
\kicker{THE ORIGINAL PROCESS}
\tocitem{exact-conflicts-and-local-statistics}{Conflicts and local statistics}
\tocitem{stopping-conditions-and-protected-labels}{Joint probabilities for prescribed residues}
\tocitem{dynamics-up-to-the-stopping-time}{Drift after normalization}
\tocitem{the-compressed-trace}{A trace bound for the conflict graph}
\tocitem{growing-the-controlled-interval}{Extending the trajectory}
\noindent Sections~1--5 show that the process reaches \(j\) and give degree and averaging estimates there. The estimate \eqref{eq1} keeps the indicator of a good history inside the probability. The trace argument uses it for growing sets of residues.
\par\medskip
\kicker{THE REMAINING CHOICES}
\tocitem{independent-occurrences-on-the-residual-hypergraph}{Independent copies of each occurrence}
\tocitem{testing-a-pair-by-a-race}{Testing a pair in time order}
\tocitem{repeated-labels-and-exceptional-orbits}{Repeated labels and exceptional sign pairs}
\tocitem{coupling-and-the-endpoint}{Returning to the original law}
\noindent The root of a search is a uniformly chosen admissible residue. Random priorities and the probability that a root is accepted are standard tools for greedy independent sets. See Gamarnik and Goldberg \cite{GG} for regular graphs of large girth and Krivelevich et al.\ \cite[Proposition~1.1 and \S7]{KMMS} for local limits.

Joint searches in priority order and trees with independent copies also appear in triangle removal \cite[\S\S3--5]{OAI} and hypergraph matching \cite[\S\S3--5]{Keevash}. Here each of the two residues has its own time limit, and a triple can block only when its later child has arrived. The typical residual graph degree tends to infinity and triples are still present. We need an error small compared with \(j/q_j\) in a probability that itself tends to zero. Equations~\eqref{eq5}--\eqref{eq7} give this precision by counting just the paths needed for a decision.
\par\medskip
\kicker{FINITE ESTIMATES AND THE FORMAL PROOF}
\tocitem{app:prefix}{Quantitative bounds before the cutoff}
\tocitem{app:finite-continuation}{Discrete priorities and repeated labels}
\tocitem{app:finite-trajectory}{Explicit parameters and the limit}
\tocitem{scope-and-reproducibility}{Lean statements and verification}
\noindent\hyperref[refs]{\textbf{References}\dotfill\pageref*{refs}}\par
\noindent The first nine sections give a complete asymptotic proof. The appendices give the finite estimates used in Lean. In particular, Appendix~B bounds repeated reads by closed walks via \eqref{eq12}--\eqref{eq17}, providing a second argument for the delicate counting step in Section~8. Appendix~C uses a larger logarithmic gap, still \(o(L)\). The two choices of gap lead to the same normalized limit.
\clearpage

\section{Conflicts and local statistics}\label{exact-conflicts-and-local-statistics}

Put \(N=2n\), \(L=\log N\), \(t_i=i/\sqrt N\), \(p_i=\exp(-3t_i^2/2)\) and
\[
 I(r)=\left\lfloor\sqrt{(2N/3)(L/2-r)}\right\rfloor,\qquad
 R=C_* L^{2/3}(\log L)^{1/3},\qquad \Lambda=\exp(R/1000).
\]

The constant \(C_*\) will be chosen sufficiently large. We write \(\lesssim_L\) for a bound up to an absolute fixed power of \(L\) and a constant. Constants inside such bounds never depend on the order of a growing moment unless specified. All estimates below are for sufficiently large \(N\).

After \(i\) choices write \(S=S_i\), \(Q=Q_i\) for the chosen and admissible sets, \(q=|Q|\). In particular \(Q_0\) omits zero. Define a simple graph \(H\) on \(Q\) by joining distinct \(x,y\) if
\[
 x+y\in S,\quad x-y\in S,\quad y-x\in S,\quad x=2y,\quad\text{or}\quad y=2x.
\]

Any newly forbidden equation involving two individually admissible labels must involve both, giving exactly this list. Choosing \(x\) removes \(A_x=\{x\}\cup N_H(x)\) from \(Q\). Thus \(g_y=|A_y|/q\) is the removal probability of \(y\), and \(E_i\Delta q=-q\bar g\), where \(E_i\) denotes expectation given the history and bars denote averages on \(Q\). Doubling contributes at most three neighbors since \(2x=w\) has at most two solutions. All links below exclude zero, the root and repeated vertices.

\lead{Links and their normalization.} A link pair at \(v\) records the other two residues in a Schur triple containing \(v\). We distinguish the two roles of the root. At a nonzero root \(v\) let the difference link consist of pairs \(\{z,z+v\}\) and the reflection link of pairs \(\{z,v-z\}\). Treat each as a simple graph. Use the following weighted rows even for roots which have ceased to be admissible.

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Row & Roots while active & Link & Edge weight \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
O & \(v\ne n\), \(\pm v\notin S\) & union & \(1\) \\
D & same & difference & \(3/2\) \\
F & \(v\ne n\), \(v\notin S\) & reflection & \(3\) \\
T & \(v=n\notin S\) & union & \(3/2\) \\
\end{longtable}

For \(v\ne n\) the difference and reflection counts are \(N+O(1)\) and \(N/2+O(1)\) respectively. At \(n\) both counts are \(N/2+O(1)\). Overlap requires a doubled endpoint to be zero or twice the root and costs \(O(1)\). All weighted degrees are bounded. Let \(D_2,D_3\) count weighted edges across \(S,Q\) and inside \(Q\) respectively. For each row track
\[
 u=\sqrt N D_2/q-3t_i,\qquad z=ND_3/q^2-3/2.
\]

Initially \(u=0\) and \(z=O(1/N)\). Freeze each coordinate just before a choice that deactivates its row. The ordinary admissible set is \(A=Q\setminus(\{n\}\cup(-S))\). At \(v\in Q\) with \(-v\in S\), both \(v+s\) and \(s-v\) for \(s\in S\) are inadmissible since adding either creates an equation with \(-v,s\). Only the reflection link contributes there, apart from doubling.

\subsection{An unconditional finite bound}\label{an-unconditional-finite-bound}

For every \(n\ge1\), writing \(K=|S_*|\), we have with probability one
\[
 4n\le 3K^2+5K+2,\qquad K\le n.
\]

Indeed \(A_x\) contains at most \(3i+4\) labels, since each chosen witness supplies at most three neighbors, doubling contributes at most three, and \(x\) itself is removed. Initially \(q=2n-1\), and summing from \(i=0\) to \(K-1\) at termination proves the first bound. For any \(a\in S_*\), the translate \(a+S_*\) is disjoint from \(S_*\) and has the same size, proving the second bound. The empty case is immediate for the upper bound. The first inequality explains the square-root lower bound. The logarithmic factor will come from tracking how the supply of choices thins out.

\section{Joint probabilities for prescribed residues}\label{stopping-conditions-and-protected-labels}

We will need upper bounds on the chance that several specific residues are still available or have already been selected. We call these \emph{protected} residues. The bounds must hold even if the observation time is the very step at which a tracked count first goes out of range.

\lead{Stopping rule.} Stop at \(I(R)\) or at first failure of any of the following conditions. Use \(Np/2\le q\le 2Np\), \(|u|,|z|\le1\) on active rows, and the auxiliary bounds below. Here \(p=p_i\), \(B=i+\sqrt N\). For the first bound count ordered representations by two distinct chosen elements.

\begin{itemize}
\tightlist
\item
  For \(w\ne0\), both sum and difference representation counts are at most \(C L^2\).
\item
  \(Y=|Q\cap(-S)|\le\Lambda Bp^{1/3}\).
\item
  \(W_v=\#\{(s,y)\in S\times Q:s=\pm2y\pm v\}\le\Lambda Bp\) for each choice of signs.
\item
  \(V_v=\#\{s\in S\cap(-S):s\ne n,\ v+s\in Q\}\le\Lambda\).
\item
  \(K_v\) counts ordered pairs \(y,z\) in the full link at \(v\) with \(y\in Q\cap(-S)\) and \(z\in Q\). Require \(K_v\le\Lambda(1+Bp^{4/3})\).
\end{itemize}

The bounds involving \(v\) are simultaneous over nonzero roots. All estimates on a transition use only its pre-state. After stopping take zero increments.

\par\smallskip\noindent\hypertarget{lemma1}{}\textbf{Lemma 1.} The probability that an auxiliary bound causes a first failure, including a simultaneous failure, is \(O(N^{-10})\).

\emph{Proof.} A nonzero sum target in \(S\) or a difference target in \(\pm S\) cannot acquire a representation. Otherwise the potential choices are bounded by a constant times \(1+D_2\) for the F or D row, or T at \(n\). In particular the chance of a positive increment is \(O(B/N)\), with bounded increments. Summing this bound gives \(O(L)\). Iterating the conditional exponential moment bound at parameter one gives \(\exp(O(L))\) for each stopped count. Markov's inequality and a union bound prove the first assertion.

\lead{A finite representation bound.} For \(\phi(x)=w-x\) or \(\phi(x)=x+w\) write \(R_\phi=|\{x\in S:x\ne\phi(x),\ \phi(x)\in S\}|\). If every pre-state guard through step \(k-1\) ensures \(q>0\) and unweighted full-link \(D_{2,w}/q\le U\), then
\[
 \Pr(R_\phi(S_k)\ge B_0,\text{ all pre-state guards hold})
 \le \exp(-B_0+e^2 k U).
\]

Indeed \(R_\phi\) increases by at most two by injectivity. An increase requires the new label or its image under \(\phi\) to complete an ordered representation. The number of potential new labels is bounded by the crossing count of the full link at \(w\). Conditional exponential moments are therefore multiplied by at most \(1+e^2U\le\exp(e^2 U)\). In this application the full-link bound follows from the active rows even when \(w\) or \(-w\) was chosen. A selected \(w\) forbids both types of crossing, while a selected \(-w\) forbids difference crossings and leaves the F row for sums. Use \(U=O((k+\sqrt N)/N)\) and \(B_0=C L^2\). The conditions in the probability apply strictly before the last transition ends, so the bound counts a failure at step \(k\).

\lead{Survival of sign pairs.} To control the other statistics we first bound the probability of specified states of \(h\) distinct sign orbits \(\{v,-v\}\) on paths satisfying the stopping conditions \textbf{before} each transition. In the ordinary link the possible chosen witnesses for an admissible endpoint \(y\) are \(v+y,v-y,y-v\). Coincidences of two witnesses in \(S\) cost \(O(L^2+1)\) by representations with targets \(\pm2v\), except for opposite witnesses, counted by \(V_v\). At \(n\) the opposite directions of a difference are already identified as one link edge, and opposite chosen translations are again charged to \(V_n\). For roots \(v\ne\pm w\), intersections of their closed neighborhoods cost \(O(L^2+1)\) by equating \(\pm v\pm s=\pm w\pm s'\). The target is nonzero, and a repeated chosen label either cancels impossibly or satisfies a doubling equation.

For a pair of admissible opposites the union of their triple neighborhoods is \(Q\cap((v+(S\cup -S))\cup(-v+(S\cup -S)))\) up to bounded exceptions. Count these by one unweighted D row (covering \(S+v\) and \(S-v\)) and the two unweighted F rows (covering \(v-S\) and \(-v-S\)). In particular the correct unweighted count before removing repetitions is \(D_{2,v}^{\mathrm D}/(3/2)+D_{2,v}^{\mathrm F}/3+D_{2,-v}^{\mathrm F}/3\), with leading term \((2+1+1)ip\). When both signs are admissible, their difference links have the same \(D_2\) crossing edges. Before excluding the root the links agree. Excluding either root can only remove a pair meeting zero or a pair \(\{x,2x\}\) with \(x=\pm v\). Neither can cross from \(S\) to \(Q\), since \(x\in Q\) implies \(2x\notin S\). Using both difference counts would count both translates twice and omit the two reflections. Repetitions between opposite translates have nonzero targets and cost \(O(L^2+1)\). Repetitions within a translate cost \(O(V_v+V_{-v}+L^2+1)\). Thus the removal hazard for a single ordinary label, a pair of opposites, the remaining label after its opposite is chosen, and the singleton \(n\) has leading term respectively
\[
 3i/N,\qquad 4i/N,\qquad i/N,\qquad 2i/N.
\]

For a union of at most \(h\) such orbits the error is \(O(h/\sqrt N+(h\Lambda+h^2L^2)/q)\). If the trajectory errors and \(|\log(q/(Np))|\) up to the pre-state are at most \(\delta\), the first summand improves to \(O(h\delta/\sqrt N)\).

Specify the choice times of all labels required to be chosen. Between those times all still required labels must remain admissible. Multiply upper bounds for survival and at each prescribed choice use \(1/q\). This multiplication follows by conditioning one transition at a time, discarding paths already stopped. If a choice would kill another required label, keeping the term only increases the bound. For a lone prescribed label whose opposite is unprescribed, split according to whether that opposite is chosen before the label's required time. If the opposite is chosen earlier, prescribe that choice too and protect both labels until then. Otherwise protect only the prescribed label and discard paths that choose its opposite before the required time.

Here is the resulting table for a fixed orientation. Put \(a=i/N\) and use \(p=p_i\).

\begingroup\centering\small\renewcommand{\arraystretch}{1.06}\begin{tabular}{@{}ll@{}}
\toprule\noalign{}
Required status & Upper factor \\
\midrule\noalign{}
chosen or admissible, single ordinary label & \(a\) or \(p\) \\
both admissible & \(p^{4/3}\) \\
one chosen and the other admissible & \(a p^{1/3}\) \\
both chosen & \(2a^2p^{-2/3}\) \\
\(n\) chosen or admissible & \(a p^{-1/3}\) or \(p^{2/3}\) \\
\bottomrule\end{tabular}\par\endgroup\pagebreak

Indeed survival with coefficient \(b\) from step \(k\) to step \(l\) gives \((p_l/p_k)^{b/3}\) up to the errors below. In a mixed orbit the choice at \(k\) contributes \(p_k^{4/3}(Np_k)^{-1}(p_i/p_k)^{1/3}=p_i^{1/3}/N\). For two choices at \(k<l\) this becomes \(p_l^{-2/3}/N^2\) and the order can be reversed. The other entries follow by one summation or none. An unprescribed earlier opposite therefore adds relative cost at most \(2a p^{-2/3}\) per ordinary label before error factors.

Multiply the table entries. For \(h=O(L/R)\), loose conditions cost a further factor \(\exp(O(h\sqrt L+h\log L))\), including \(2^{2h}\) for choice denominators. Indeed the summed hazard errors are bounded by \(O(h\sqrt L)+L^{O(1)}(h\Lambda+h^2)e^{-R}\). Omitting prescribed steps in the survival sum and replacing sums by integrals costs \(L^{O(1)}h^2/\sqrt N\). The product bound \(1-x\le e^{-x}\) suffices. For the sharper conditions through \(I(r)\), \(r\ge R\), \(h=O(r)\), \(\delta=e^{-cr}\) with fixed small \(c>0\), the additional factor including unprescribed choices is at most
\[
 1+L^{O(1)}(e^{-cr}+\Lambda e^{-r}+N^{-1/6}).
 \tag{1}\label{eq1}
\]

Here \(a p^{-2/3}\lesssim_L N^{-1/6}\) and each prescribed denominator costs at most \(e^\delta\). Formula \eqref{eq1} is an upper bound with the good-path indicator included. It does not assert conditional independence given a future good event.

For \(Y,W,V,K\) each witness involves one or two orbits, and each orbit occurs in a bounded number of possible witnesses for fixed root and signs. In \(W\) internal orbit coincidences solve an equation with coefficient \(\pm1\) or \(\pm3\), hence give \(O(1)\) exceptions. In \(V,K\) they violate the required statuses or distinctness. Witnesses involving \(n\) cost \(O(1)\). The table, summed over the \(O(N)\) possibilities per statistic, gives respective scales, up to powers of \(L\),
\[
 Bp^{1/3},\quad Bp,\quad 1,\quad 1+Bp^{4/3}.
\]

In particular the third estimate uses \(Na^2p^{1/3}\), while the last uses \(Nap^{4/3}\). For a finite family of \(M\) possibilities say witnesses conflict if their sets of orbits intersect. Include self-conflicts. Let \(D=O(1)\) bound the number of conflicts of any given witness. If the number of successes \(X\) is at least \(Dm\), greedy deletion leaves at least \(m\) pairwise disjoint successes. Thus for \(h\le m\), if each fixed disjoint \(h\)-set succeeds with probability at most \(P_h\) including the pre-state guards, counting successful disjoint subsets gives
\[
 \binom mh\Pr(X\ge Dm,\text{ guards})\le \binom Mh P_h,
 \qquad
 (m+1-h)^h\Pr(X\ge Dm,\text{ guards})\le M^h P_h.
\]

The second inequality multiplies through by \(h!\). Take \(h=\lceil 10^5L/R\rceil\) and \(m=\lfloor\Lambda\mu/(2D)\rfloor\) with \(\mu\) the corresponding scale above. This covers the bounded exceptional witnesses since \(\Lambda\mu\to\infty\). Applying the table on \(O(h)\) disjoint orbits gives \(M^h P_h\le\mu^h\exp(O(h\sqrt L+h\log L))\) using \(M=O(N)\). Since \(R\gg\sqrt L+\log L\), the failure probability per test is at most \(N^{-20}\). Taking the union over roots, signs and times proves the lemma. \(\square\)

Appendix~\ref{app:prefix} gives a finite version of the argument. In particular, \eqref{eq1a} sums over the possible choice times without explicitly enumerating them.

\clearpage
\section{Drift after normalization}\label{dynamics-up-to-the-stopping-time}

For the ratios defined in Section~1 we can subtract the average removal rate before estimating the errors. The important terms that survive this cancellation involve averages over neighbors.

Extend the ordinary \(u\) values on \(A\) by their average \(\mu\) to \(Q\setminus A\). This is possible since \(q\gg i+1\). Let \(a_v\) and \(c_v\) be their weighted means on the admissible endpoints of \(D_2\) and \(D_3\) in a given row, using both endpoints for \(D_3\). Use \(\mu\) for an empty average.

\par\smallskip\noindent\hypertarget{lemma2}{}\textbf{Lemma 2.} At every state before stopping the active coordinates satisfy, with \(b_i=L^{C}\Lambda/(Np_i)\) for an absolute sufficiently large \(C\),
\[
\begin{aligned}
 E_i\Delta u_v&=\{2z_v+(3t_i+u_v)(\mu-a_v)\}/\sqrt N+O(b_i),\\
 E_i\Delta z_v&=2(3/2+z_v)(\mu-c_v)/\sqrt N+O(b_i),\\
 E_i\Delta\log(q/(Np_i))&=-\mu/\sqrt N+O(b_i).
\end{aligned}\tag{2}\label{eq2}
\]

For each such error coordinate \(e\), including the logarithm,
\[
 E_i|\Delta e|\lesssim_L 1/\sqrt N,\qquad
 |\Delta e|\lesssim_L \Lambda/(\sqrt Np_i),\qquad
 E_i|\Delta e|^2\le b_i.
 \tag{3}\label{eq3}
\]

\emph{Proof.} All \(|A_x|\lesssim_L\sqrt Np\) by the four rows. Ordinary \(g_y=(3t_i+u_y)/\sqrt N+O((L^2+\Lambda)/q)\) by the multiplicity bounds. Averaging over \(Q\) costs a further \(O_L((Y+1)/(\sqrt Nq))\), absorbed by \(b_i\). Here and below \(O_L\) allows the same polylogarithmic loss as \(\lesssim_L\).

For a moment ignore freezing. Orient each admissible pair in the row in both ways. It creates a new crossing edge when its first endpoint is chosen unless the second is removed too. If the pair has prescribed difference, a conflicting sum requires \(s=\pm2y\pm v\) for an endpoint \(y\). A prescribed sum similarly requires a conflicting difference. A conflict of the prescribed type is impossible while active. Doubling contributes \(O(1)\) exceptions by linear equations with coefficients of magnitude at most three. Hence, writing sums with row weights understood,
\[
 E_i\Delta D_2=2D_3/q-\sum_{(s,y)}g_y+O((1+\textstyle\sum W_v)/q).
\]

The sum over \(W_v\) runs over the four signs. For \(D_3\) the exact expression is \(-\sum_{\{y,w\}}(g_y+g_w-|A_y\cap A_w|/q)\). The intersection costs \(O(L^2+1)\) except for \(O(1)\) opposite pairs per row, where it costs \(O_L(\sqrt Np)\). An exceptional endpoint of \(D_2\) of form \(-s'\) gives a nonzero representation of \(\pm v\), up to bounded doubling exceptions. Thus \(D_2\) has \(O(L^2+1)\) exceptional endpoints and \(D_3\) has \(O(K_v+1)\).

More explicitly, for \(m=1,2\), a row count \(X\) and a step with \(z_x=|A_x|/q\le\delta\le1/2\), put
\[
 R_m=\frac{X'}{(q')^m}-\frac{X}{q^m}-\frac{\Delta X + m X z_x}{q^m}.
\]

Then \(|R_m|\le12\delta(|\Delta X|+\delta |X|)/q^m\). To see this multiply by \(q^m\). For \(m=1\) the remainder is \(z_x(\Delta X+Xz_x)/(1-z_x)\). For \(m=2\) it is \(z_x((2-z_x)\Delta X+(3-2z_x)X z_x)/(1-z_x)^2\). In particular each surviving crossing edge contributes its local difference \(\bar g-g_y\) to the linear part, and each oriented inside edge contributes \(2\bar g-|A_y\cup A_w|/q\).

Substitute these expressions in the first differences of \(\sqrt N D_2/q\) and \(ND_3/q^2\). The terms with the common hazard \(3i/N\) cancel against differentiation of the denominators. The remaining main terms give \eqref{eq2}. To make explicit the error accounting, birth failures, common removals and exceptional endpoints respectively cost at most polylogarithmic multiples of
\[
 \frac{\sqrt N(1+\Lambda Bp)}{q^2},\qquad
 \frac{1}{q}+\frac{N\sqrt Np}{q^3},\qquad
 \frac1q+\frac{\sqrt N(1+\Lambda(1+Bp^{4/3}))}{q^2}.
\]

Each is absorbed into \(b_i\) since \(\sqrt Np\ge e^R\). Also \(|\Delta q|/q\lesssim_L N^{-1/2}\), so the next denominator stays positive.

For a nonfreezing choice \(x\), at most \(O(L^2+\Lambda)\) old crossing edges disappear. Indeed, intersect the row endpoints with \(A_x\) as in \hyperlink{lemma1}{Lemma~1}. The only newly relevant case \(x=-v\) for row F gives \(v-s=s'-x\), or \(s'=-s\), charged to \(V_v\) after reversing the sign of \(s\). At most a bounded number of edges are born. Further \(|\Delta D_3|\le C|\Delta q|\). These prove the jump bounds and show that Taylor remainders in the two ratios cost \(O(b_i)\) by multiplying the first-order absolute terms by \(O_L(1/\sqrt N)\). On a freezing choice the hypothetical ratio increments cost at most \(O_L(1)\) since all crossing edges total \(O_L(\sqrt Np)\). Omitting these choices costs \(O_L(1/q)\) in expectation. The logarithm uses \(\log(p_{i+1}/p_i)=-3i/N-3/(2N)\). Finally the expected absolute changes in the counts are bounded by births plus individual endpoint losses, at most \(O_L(D_3/q+D_2/\sqrt N)\) and \(O_L(D_3/\sqrt N)\) respectively. This proves the first two bounds of \eqref{eq3}, whose product gives the third. \(\square\)

\section{A trace bound for the conflict graph}\label{the-compressed-trace}

The term \((3t_i+u_v)(\mu-a_v)\) in \eqref{eq2} could amplify an error too quickly if we bounded the second factor by twice the maximum error. We estimate the averaging operator on the ordinary set \(A\) instead. This section gives the improvement on an interval where we already have some control. Section~5 uses it to enlarge the interval.

For \(R\le r\le L/2\), write \(P(r)\) for the assertion that with failure probability at most \(e^{-cr}\) all conditions hold through \(I(r)\) and the three tracking errors \(u,z,\log(q/(Np_i))\) have magnitude at most \(e^{-cr}\) there. Take \(c>0\) small and fixed. Fix a small constant \(\beta>0\) as in Section~\ref{growing-the-controlled-interval} and put \(i_0=I((1/2-\beta)L)\). Suppose \(P(r)\) holds. At \(i_0\le i\le I(r)\) let \(G_i\) denote the nested event of these bounds through \(i\). On \(A\) define the symmetric matrix with zero diagonal
\[
 M_{xy}=[x+y\in S]+[x-y\in S]+[y-x\in S]\quad(x\ne y),\qquad d_i=3ip_i.
\]

Its row sums equal \(d_i(1+O_L(e^{-cr}+\Lambda e^{-r}))\). Indeed a repeated expression with the same chosen label costs \(O(1)\) per row, and endpoints outside \(A\) cost \(O(L^2+1)\). Here \(i\asymp\sqrt{NL}\).

\par\smallskip\noindent\hypertarget{lemma3}{}\textbf{Lemma 3.} For even \(m\in[4L/r+4,4L/r+6]\),
\[
 E[\mathbf1_{G_i}\operatorname{tr}(M/d_i)^m]\le 1+\exp(-(c-o(1))r).
\]

\emph{Proof.} A term is a cyclic sequence of \(m\) admissible labels with adjacent entries distinct and a choice of one of the three expressions on each edge. Let \(k,l\) count the sign orbits of the admissible and nonsingleton chosen labels respectively. Let \(v,w\) count their doubly occupied orbits and \(e\) indicate the chosen label \(n\). The two classes of orbits are disjoint by definition of \(A\). When \(k=l=m\), at most \(N^m\) assignments per expression sequence contribute. Formula \eqref{eq1} bounds their total by \((3ip)^m(1+\exp(-(c-o(1))r))\).

Otherwise fix the counts \(k,l,v,w,e\). We bound the number of assignments, including the expression choices, by \(\exp(O(m\log(m+1)))N^D\) with \[
 D=\begin{cases}
   \min(k,l+1),&2l\le m,\\
   \min(k,l),&2l>m .
 \end{cases}
\] Choosing one representative of each of the \(k\) admissible orbits costs at most \(N^k\), then each vertex has at most \(2k\) choices and each edge at most three expressions. Alternatively choose one representative per nonsingleton selected orbit and the initial vertex, costing at most \(N^{l+1}\). Each transition from a fixed vertex has at most \(3(2l+1)\) choices, since the witness is either a signed representative or \(n\), and a fixed expression and witness determine the next vertex.

When \(2l>m\), some nonsingleton selected orbit occurs on exactly one edge. Mark this edge, and leave its witness unspecified. Choose the initial vertex and representatives of the other \(l-1\) orbits, costing at most \(N^l\). From the initial vertex traverse the cycle in both directions until reaching the marked edge. Each step has at most \(3(2l-1)\) choices, also in reverse since each of the three equations determines either endpoint given the other. Now both endpoints of the marked edge are known, leaving at most three expressions. The mark costs a further factor \(m\). This argument works without a primality assumption.

Put \(b=-\log p/L\). By the table the normalized contribution for each choice of counts is bounded by \(\exp(O(m\log L+m\log(m+1)))\) times \(N\) to the power
\[
 D-(m+l)/2+b(m-k)
 +w(-1/2+2b/3)+e(-1/2+b/3)-bv/3 .
\]

The last three terms are nonpositive. When \(D\le\min(k,l)\), splitting at \(k=l\) gives a bound \(-(1/2-b)\) outside the main case. Otherwise \(k\ge l+1\) and the exponent is at most \(1/2-(1/2-b)(m/2-1)\). As \(1/2-b\ge r/L\), both losses are at least \(r/L\). All pattern and polylogarithmic costs have logarithm \(o(r)\) since \(r^2\gg L\log L\). This proves the lemma. \(\square\)

Let \(s=\lceil C_s L/r\rceil\) with \(C_s\) fixed sufficiently large, and use counting \(\ell^s\) norms. On \(G_i\) the top eigenvalue of \(M/d_i\) lies within the row error of one by the constant vector and the maximum row sum. Subtracting its even power in \hyperlink{lemma3}{Lemma~3} leaves expected remaining even powers, with the indicator, at most \(\exp(-(c-o(1))r)\). Markov shows that except with probability \(\le e^{-0.97cr}\), including \(G_i^c\), all other eigenvalues in absolute value are at most \(e^{-cr/(100m)}\). Call the exceptional times bad. On good times the squared projection of the constant unit vector off the top eigenspace is at most a constant times the row error, by the Rayleigh quotient. Thus on zero-sum inputs the Euclidean norm is at most \(C e^{-cr/(100m)}\). Precompose with subtraction of the mean, which has infinity norm at most two. The Riesz--Thorin interpolation theorem applied to these two bounds gives \(\ell^s\) operator norm at most
\[
 C\exp(-2cr/(100ms))\le L^{-3}
\]
by increasing \(C_*\) after fixing \(C_s\). This estimate, up to a constant, holds for the ordinary \(D_2\) endpoint average taking extended inputs minus their mean. Its rows have denominator \(D_2=d_i(1+O_L(e^{-cr}))\) and the multiplicity correction on \(A\) has bounded row and column sums. It also holds for the simple graph obtained by merging multiple witnesses and retaining just conflicts witnessed by \(S\), whose correction has absolute row and column sums \(O(L^2+\Lambda)\).

The corresponding \(D_3\) endpoint operator always has bounded norm on the stopped interval. Row sums are bounded, and an ordinary endpoint \(y\) occurs in at most \(2D_{3,y}\) positions by symmetry of the triple relation. The row denominators are comparable to \(Np^2\) when \(|z|\le1\). Analogously the \(D_2\) operator has bounded norm after \(i_0\) even at bad times. These assertions use interpolation of row and column bounds and projection off the current mean. Finally, by just one more Markov inequality,
\[
 \Pr\left(\sum_{i=i_0}^{I(r)}(1+t_i)\mathbf1_{\rm bad}/\sqrt N>1\right)
 \le e^{-0.9cr}.
 \tag{4}\label{eq4}
\]

The sum of the deterministic weights is \(O(L)\). We need only this bound on the total weight of bad times. Appendix~\ref{app:prefix}, \isec{elementary-trace-criterion-used-in-lean}, gives a proof using row means and dyadic levels in place of the spectral theorem and interpolation.

\section{Extending the trajectory}\label{growing-the-controlled-interval}

First we establish a short interval of control directly. Each later step of the induction sharpens the old estimate by averaging, leaving enough room to use the absolute drift bound on the new segment.

\lead{Noise.} We use the following form of a bounded-increment martingale inequality, in the spirit of Freedman \cite{Freedman}. Let \(Z_i\) be increments with conditional mean at most zero, \(|Z_i|\le J\), and \(E_iZ_i^2\le v_i\) on legal pre-states. Suppose \(J>0\), the \(v_i\) are deterministic and \(\sum v_i\le V\). For \(b>0\) the probability of a partial sum reaching \(b\), including the last increment from a legal pre-state, is at most \(\exp(-b^2/(4V+2bJ))\). Indeed \(e^x\le1+x+x^2\) for \(|x|\le1\), so for \(\lambda=b/(2V+bJ)\) each conditional exponential costs at most \(\exp(\lambda^2v_i)\). Backward induction on the remaining time bounds the crossing probability from remaining threshold \(a\) by \(\exp(-\lambda a+\lambda^2\sum_{\rm remaining}v_i)\), since the bound is at least one for \(a\le0\) and otherwise the next step uses the displayed conditional estimate. Substitution gives the claim. For centered increments from raw jumps bounded by \(J_i\), one may use \(2\max_i J_i\) for the jump cap and any deterministic upper bounds on \(J_i E_i|\Delta e|\) for the variance caps. Apply the same argument to negated increments for the other direction. \par For a deterministic endpoint \(I(r)\) the conditional variance sum and maximal centered jump from \eqref{eq3} are each at most \(L^C\Lambda e^{-r}\) after increasing \(C\). Hence, except with probability \(\le e^{-L^2}\) after a union over \(O(N)\) stopped coordinates, all cumulative centered increments up to that endpoint are bounded by
\[
 M(r)=L^{C+4}\sqrt{\Lambda}\, e^{-r/2}.
\]

Indeed the exponent for a threshold \(x\) is at least \(x^2/(4V+2Jx)\) for variance cap \(V\) and centered jump cap \(J\). Deterministic remainders in \eqref{eq2} sum to at most \(L^C\Lambda e^{-r}\). The same bounds apply to copies frozen upon leaving \(A\), retaining the last update on closure and using the pre-choice freeze on deactivation. This follows by multiplying the already defined increments by the predictable indicator of membership in \(A\).

Let \(E\) be the maximum absolute tracking error. By \eqref{eq2} the leading drift is bounded by \(C_0(1+t_i) E/\sqrt N\) with an absolute \(C_0\). The discrete Gronwall bound used below follows by iterating \(f_k\le a+\sum_{j<k}b_jf_j\) to get \(f_k\le a\prod_{j<k}(1+b_j)\) for nonnegative coefficients. The total coefficient between \(I(r)\) and \(I(r')\), \(r'\le r\), is at most \(C_1(r-r'+\sqrt L)\), also from time zero when \(r=L/2\).

\lead{Starting the induction.} Choose \(\beta>0\) so small that \(C_1\beta<0.001\) and \(\beta<0.001\). Up to \(i_0\), direct Gronwall from the initial \(O(1/N)\) errors gives \(E\le N^{-0.24}\) except for the auxiliary and martingale failures. This closes the stopping conditions, since it includes the transition that would first violate them. Thus \(P((1/2-\beta)L)\) holds for fixed \(0<c<0.01\).

\lead{Improving the old interval.} Now assume \(P(r)\) for \(r\le(1/2-\beta)L\). Fix a constant \(0<\theta<0.01\) with \(C_1\theta<0.01\), and put \(r'=(1-\theta)r\ge R\). On the old interval start the ordinary frozen copies at \(i_0\), setting irrelevant entries to zero. The leading drift of their two vectors in the sum of their \(\ell^s\) norms is bounded in norm by that sum times
\[
 \frac{C}{\sqrt N}\big(1+(1+t_i)(L^{-3}+\mathbf1_{\rm bad})\big).
\]

Indeed only active ordinary admissible rows have nonzero increments. Restricting the input to these rows is a contraction, and projecting off the average costs at most two. Multiplication by the row factors in \eqref{eq2} costs at most \(3t_i+1\) and five. By \eqref{eq4} the accumulated coefficient is \(O(\sqrt L)\). The cumulative noise and deterministic source in this norm are bounded by \(O(N^{1/s})(M(r)+N^{-0.24})\) including the initial values. We apply Gronwall to summed increments, so no expectation of a norm of martingale differences enters. Choose \(C_s\) with \(1/C_s<c/100\). Since \(N^{1/s}\le e^{r/C_s}\) and \(\sqrt L=o(R)\), every ordinary admissible coordinate has magnitude at most \(e^{-0.47r}\) throughout the old interval starting at \(i_0\). For the remaining active rows first sum the \(z\) equation and then the \(u\) equation. All averages use only ordinary admissible inputs, and all row factors are \(O(1+t_i)\), costing only powers of \(L\). The same holds for the logarithm. Thus \(E\le e^{-0.46r}\) at the old endpoint.

\lead{Extending the interval.} On the new interval use the absolute drift bound, the martingale bound \(2M(r')\) for differences of partial sums, and the same remainder estimate. Up to and including any first failure,
\[
 E\le (e^{-0.46r}+3M(r'))\exp(C_1(\theta r+\sqrt L))\le e^{-0.4r}.
\]

This closes the new tracking bounds. A probability detail is important when \(\theta\) is small. In \eqref{eq4} replace the eigenvalue threshold \(e^{-cr/(100m)}\) by \(e^{-\theta cr/(10m)}\). Increase \(C_*\) to preserve interpolation. The exceptional probability per time is now \(\le e^{-(1-\theta/4)cr}\) by the same trace calculation, and the weighted exceptional probability is \(\le e^{-(1-\theta/2)cr}\). Together with \(e^{-cr}\) for the old interval and the auxiliary and martingale failures, this is at most \(e^{-cr'}\) for large \(N\). Thus \(P(r')\) holds. All constants are uniform, so iteration stops at some
\[
 R\le r<R/(1-\theta),\qquad j=I(r)\sim\sqrt{NL/3}.
\]

This proves the lower bound and gives the precision needed below. Reapply the spectral estimate at the single time \(j\). Write \(\mathcal G\) for the resulting good prefix event including \(G_j\). It has probability \(1-o(1)\). Since
\[
 q_j=(1+o(1))Np_j=(1+o(1))\sqrt N\,e^r
\]
on this event, even taking the trivial bound of \(q_j\) for the continuation would lose a factor of order \(e^r/\sqrt L\). We now switch from counting available residues to bounding the chance that an individual residue is chosen.

\clearpage\section{Independent copies of each occurrence}\label{independent-occurrences-on-the-residual-hypergraph}

Fix a prefix in \(\mathcal G\). The remaining restrictions are pairs and triples. An earlier selection in a conflicting pair rules out the other member. For a triple, two earlier selections are needed to block the third member. We first study a tree in which each new occurrence of a residue receives fresh randomness. Sections~7--9 quantify the error this introduces.

 Write \(p=p_j\), \(d=3jp\), \(e=3Np^2/2\), \(\rho=e/d^2=N/(6j^2)\). Then \(\log d=r+O(\log L)\) and \(\rho=\Theta(1/L)\). On \(A\) keep the simple graph of arithmetic conflicts witnessed by \(S\), omitting doubling for now, and all distinct Schur triples inside \(A\). Each vertex has graph degree \(d(1+O(e^{-c_1r}))\) and triple degree \(e(1+O(e^{-c_1r}))\) for \(c_1=c/2\), by the row bounds, \(V,K\) and the nonzero representation bounds. Write \(D_2(v),D_3(v)\) for these two degrees on \(A\), distinguishing them from the full link counts. Write \(B\) for the simple adjacency matrix divided by \(d\). On centered vectors its \(\ell^s\) norm is \(O(L^{-3})\) as above.

\lead{The tree recursion.} Unfold each rooted query into a tree of occurrences. Each vertex occurrence has one child for each incident graph edge and two children for each incident triple, omitting the parent edge or triple. Each occurrence has an independent uniform clock on \([0,d]\). Accept when no earlier accepted child or pair of accepted children blocks the vertex. This recursion is well-defined almost surely since for fixed \(N\) a descending path of length \(k\) has probability at most \(1/k!\) per path and branching is bounded.

For a root \(v\) let \(a_v(t)\) be the integral from zero to \(t\) of its acceptance probability when forced to arrive at the integration time. Denote deletion of a parent edge \(h\) by a subscript \(v\to h\). Independence gives
\[
 a'_v(t)=\prod_{h=\{v,w\}}(1-a_{w\to h}(t)/d)
 \prod_{h=\{v,y,z\}}(1-a_{y\to h}(t)a_{z\to h}(t)/d^2).
\]

The same formula omitting one factor gives the corresponding parent-deleted derivative. Compare with
\[
 a'=P=\exp(-a-\rho a^2),\quad a(0)=0.
\]

The scalar solution exists uniquely on \([0,d]\) by inversion of \(u\mapsto\int_0^u\exp(v+\rho v^2)\,dv\), a strictly increasing function tending to infinity. It extends to a neighborhood of zero. The inequalities \(0\le a(t)\le\log(1+t)\) follow by differentiating \(\exp(a(t))\). Since \((1/P)'=1+2\rho a\), integration gives
\[
 \frac1{1+(1+2\rho\log(1+d))t}\le P(t)\le\frac1{1+t}.
\]

In particular \(P=(1+o(1))/(1+t)\) uniformly up to \(d\). Integrating the upper bound also gives \(F(d)/d\le2\log(1+d)/d\) whenever \(F(0)=0\) and \(F'\le2P\).

\par\smallskip\noindent\hypertarget{lemma4}{}\textbf{Lemma 4.} Uniformly over good prefixes and \(0\le t\le d\), every root and parent-deleted integral equals \(a(t)+o(1)\) and its derivative equals \((1+o(1))P(t)\).

\emph{Proof.} Stop upon absolute deviation one for any integral. Until then the deletion of one factor changes a derivative by at most \(O(r/d)\) times the full derivative. Integrating gives difference \(O(r^2/d)\) in messages. Use the time variable \(z=a(t)\) and set \(x_v=a_v(t)-z\). Expanding logarithms in the product gives
\[
 \frac{dx_v}{dz}=\exp\left(-[Bx]_v-\frac1{d^2}
 \sum_{\{v,y,w\}}\{z(x_y+x_w)+x_yx_w\}+E_v\right)-1,
 \qquad |E_v|\lesssim_L e^{-c_1r}+1/d.
\]

Indeed quadratic Taylor costs are \(O(r^2/d+\rho r^4/d^2)\) and replacing deleted messages costs \(O((1+\rho r)r^2/d)\). Write \(x=\mu\mathbf1+y\), \(\sum y_v=0\). The scalar exponent is \(-\mu(1+2\rho z+\rho\mu)\) up to the row error, and hence has sign opposite to \(\mu\). The remaining terms have normalized \(\ell^s\) norm bounded by
\[
 C(L^{-3}+\rho(z+1))\|y\|_s+O_L(e^{-c_1r}+1/d).
\]

Here the norms use the uniform probability on \(A\). The absolute endpoint incidence matrix of triples divided by \(e\) has bounded row and column sums. The quadratic difference uses \(|x_yx_w-\mu^2|\le |y_y|+|y_w|\) where the subscripts denote vertex coordinates. The exponential is uniformly Lipschitz on the bounded range under consideration. Subtract the mean in the vector equation and use the restoring sign in the scalar equation. Integration bounds \(|\mu|+\|y\|_s\) by Gronwall with exponent \(O(r/L^3+\rho r^2)=o(r)\). Converting to the maximum costs at most \(N^{1/s}\le e^{cr/100}\). Hence every error, including parent deletion, is exponentially small in \(r\). Continuity closes the stopping condition and the derivative estimate follows by substitution. \(\square\)

\subsection{Link counts at the restart}\label{link-counts-at-the-restart}

To see the degree estimates used above, write \(P_v=Q\cap(v+S)\), \(F_v=Q\cap(v-S)\). For the reflection, difference and singleton links, the unweighted crossing counts are bounded above by \(|F_v|\), \(|P_v|+|P_{-v}|\) and \(|P_v|+|F_v|\) respectively. For the singleton the two translation images coincide. Thus lower bounds \(3t-\delta\) on the active weighted F, D and T counts imply the three row lower bounds in \isec{recovering-the-union-hazard-from-local-rows} with \(a_0=\delta\).

Conversely, we must account for repeated witnesses and for discarded endpoints. Write \(B_0\) for the representation cap and \(V\) for a bound on \(|P_v\cap F_v|\), which is at most \(V_v+1\). For \(v\in A\), let \(D_{2,v}^{\rm O},D_{3,v}^{\rm O}\) be the full link counts. With the notation of Section~\ref{independent-occurrences-on-the-residual-hypergraph} for the graph and triple degrees,
\[
 0\le D_{2,v}^{\rm O}-D_2(v)\le V+7(B_0+2)+3,
 \qquad |D_{3,v}^{\rm O}-D_3(v)|\le K_v+6.
\]

Indeed the arithmetic graph neighbors are exactly the points of \((P_v\cup P_{-v}\cup F_v)\cap A\) other than \(v\). A crossing projects onto every such neighbor. Within this union the excess of the three separate counts is at most \(V+4(B_0+2)\). Among discarded endpoints with \(-y\in S\), the map \(y\mapsto-y\) produces one of three representations of \(\pm v\), each costing at most \(B_0+2\). Self-opposites and the root cost at most three more. For triples, an endpoint with opposite selected costs \(K_v\) in the first position. There are at most two self-opposites, each incident to at most three positions. Apply the same argument after swapping positions and divide by two. At \(j\), the tracked counts are \(d(1+O_L(e^{-cr}))\) and \(e(1+O_L(e^{-cr}))\), and \(K_v+6\lesssim_L\Lambda(1+(j+\sqrt N)p^{4/3})\). Dividing the two loss bounds by \(d\) and \(e\) proves the claimed precision.

\section{Testing a pair in time order}\label{testing-a-pair-by-a-race}

Conditional on the prefix, give all real labels in \(Q\) independent uniform times on \([0,d]\). In increasing order accept precisely when no earlier accepted labels complete a conflict or triple. The next admissible label is uniform because the remaining order is uniform and inadmissibility persists. This gives the original continuation, including doubling and all special labels.

First analyze the independent occurrence model. In a query initialize the child clocks of every incident candidate. Test candidates in order of activation, the single clock for an edge or the larger child clock for a triple, up to the requested time. Stop at the first successful blocker. To test a triple, initialize \textbf{both} child lists. Merge them by activation time, each with its own cutoff at the child's arrival. Recursively test events in this order until either child finds a blocker, in which case the triple fails. If both lists exhaust their cutoffs, the triple succeeds. The cursors are retained throughout. This evaluates the exact recursive predicate by descending times.

In the actual search omit the parent constraint before loading its clocks. It contains a later residue, so it cannot block a child. Read the new clocks for the combined lists before starting any test. A repeated read stops the comparison, as detailed below. This distinction between \emph{reading} a clock and \emph{testing} a candidate matters for the error bound.

\lead{The extra survival factor.} In particular at an event of time \(s\) for one child, the other child with clock \(W\) must have survived up to \(\min(s,W)\).

Consider a prescribed path of \(k\) tested candidates with activation times \(t_1>\cdots>t_k\), including \(b\) graph edges and \(c'\) triples. Write \(m=b+2c'\) and \(t_{k+1}=0\). At each test the off-path candidates at that vertex must have no earlier successful blocker. By \hyperlink{lemma4}{Lemma~4} this has probability at most \(C/(1+t_i)\), even after deleting a bounded number of path candidates, whose factors are \(1-O(r/d)\). The sibling survival just described adds \(C/(1+\min(s,W))\) when proceeding through a triple from time \(t\) to the next event at time \(s\). These events involve disjoint occurrence branches after fixing the path clocks.

If the continuing child is earlier, its clock ranges from \(s\) to \(t\) and the sibling has clock \(t\), costing at most \(Ct/(1+s)\) upon integration. If it is later the integral without the constant is
\[
 \int_0^t\frac{du}{1+\min(s,u)}
 =\log(1+s)+(t-s)/(1+s)
 \le (1+\log(1+d))\frac{1+t}{1+s}.
\]

The extra ratios telescope to at most \(1+d\), since each is at least one and inserting missing ratios produces the full telescoping product. Integrating over the ordered activation times, with one density \(1/d\) per clock, gives path probability at most
\[
 d^{-m}(1+d)C^k(1+\log(1+d))^{c'}\frac{\log^k(1+d)}{k!}.
 \tag{5}\label{eq5}
\]

Summing over choices of edges and continuing children replaces the factor after \(1+d\) by at most \([C\log(1+d)(1+C\rho(1+\log(1+d)))]^k/k!\). Put \(a=C\log(1+d)(1+C\rho(1+\log(1+d)))\). Because \(\rho\log d=o(1)\), one can take \(K=\lceil C_K\log(1+d)\rceil\) with fixed \(C_K\) large enough that \(K\ge\mathrm e a+31\log(1+d)\). The exponential series gives \(a^K/K!\le\exp(\mathrm e a-K)\) by retaining the \(K\)-th term at \(\mathrm e a\). Thus the probability of depth exceeding \(K\) is at most \((1+d)^{-30}\).

\lead{Two specified reads.} A read may occur before a test. To specify any two reads up to depth \(K\), keep the common tested path and its two arms, retaining the sibling at each triple and appending at most one raw incident candidate per arm. At the split discard the tests at the splitting vertex and, for a split through one triple, the sibling survival involving the other arm. One can also discard the immediately preceding sibling condition, thereby ending the common path with cutoff zero. This deletes only a bounded number of factors, each bounded below by a constant times \(1/(1+d)\) by \hyperlink{lemma4}{Lemma~4}. Equivalently integrate the bounded number of junction clocks without restrictions and apply \eqref{eq5} to each remaining chain with arbitrary initial cutoff. All remaining off-path restrictions are disjoint. A raw candidate costs at most \(d^2\) relative to its densities. Hence for any fixed labelled certificate with \(m\) child slots the probability of reaching its specified reads is at most
\[
 d^{-m}d^{O(1)}\exp(O(K\log(K+2)))=d^{-m}N^{o(1)}.
 \tag{6}\label{eq6}
\]

The same estimate holds for an omitted constraint detected upon list initialization, with no test imposed on the last edge. The number of unlabelled shapes, signs and partitions is \(\exp(O(K\log(K+2)))=N^{o(1)}\). These are bounds in the independent model before any conditioning on absence of repeated labels.

\section{Repeated labels and exceptional sign pairs}\label{repeated-labels-and-exceptional-orbits}

Before reading new clocks, inspect the constraints in a fixed order. Treat the two children of a triple as a single batch. Stop at the first batch that meets any of the following conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  An admissible label is \(n\) or its opposite belongs to \(S\cup Q\).
\item
  A graph witness in \(S\) is \(n\) or its opposite belongs to \(S\cup Q\).
\item
  A real admissible label is read a second time, or an omitted doubling edge is encountered.
\end{enumerate}

Check the root too. When processing a list, include real constraints leaving \(A\) in the check for the first event. In a simple edge with several witnesses any exceptional witness suffices. For counting choose one witness per occurrence, choosing the exceptional one at an offending edge. The checks are global functions of the prefix. In particular all earlier clean labels lie in distinct nonsingleton sign orbits except that a chosen witness may recur with the same sign.

\par\smallskip\noindent\hypertarget{lemma5}{}\textbf{Lemma 5.} For a uniform root in \(Q\), let \(F_s\) be the probability that one of these events occurs before the depth cutoff, given prefix \(s\). Then \(\mathbb E[\mathbf1_{\mathcal G} F_{S_j}]\le N^{-1/6+o(1)}\).

\emph{Proof.} Take the path to the offending read and, for a repetition, the path to its earlier occurrence. Their union is a tree of candidates, in which each graph edge adds one child and each triple adds two. For now omit doubling. Write \(b,c'\) for their counts, \(m=b+2c'\), \(v\) for the number of distinct actual admissible labels, \(l\) for distinct chosen witnesses and \(h=b-l\). With \(O(N^{D+o(1)})\) possible assignments of the labels, formula \eqref{eq1} gives expected count divided by \(d^m\) at most
\[
 N^{D-(v+l)/2+o(1)} \tag{7}\label{eq7}
\]
before exceptional-orbit corrections. Indeed \(a=j/N\), \(p=N^{-1/2}e^{r+o(1)}\), \(d=3jp\), and \(v-m\le1\). The factors of \(e^r\) cancel except for at most one and the powers of \(\sqrt L\) have exponent \(l-m\le0\). The precise bound \eqref{eq1} applies because the number of labels is \(O(r)\), regardless of their fixed signs and additive relations.

The root, \(l\) witnesses and one freely assigned child per triple determine every label. Thus \(D\le1+l+c'\). One can reroot at any vertex. An extra linear congruence with some nonzero coefficient costs a dimension, since the coefficients have magnitude \(N^{o(1)}\). In the initial parameterization each admissible label has coefficients in \(\{0,\pm1\}\) on root and free triple parameters, at least one nonzero. This follows by assigning a fresh child at each triple and solving for the other using the parent and that child.

\textbf{One repetition.} Then \(v=m\). Along the path between the identified occurrences, any triple provides a fresh free parameter (the third incident vertex) with coefficient \(\pm1\) after rerooting at the first occurrence. This gives \(D\le l+c'\) and exponent at most \(-h/2\). For an all-graph path the same holds unless closure is an identity. In that case every witness on the path occurs at least twice there. Path length is at least three by simplicity, omission of the parent edge and single initialization of each row. Thus \(h\ge2\), and even \(1-h/2\le0\).

\textbf{Two repetitions on the last triple.} Now \(v=m-1\) and no new parameter is needed for that triple, so \(D\le l+c'\). The exponent is at most \(1/2-h/2\). If \(h=0\), each prior graph equation has its own witness variable. A new identically satisfied Schur equation on three old vertices would be a linear combination of the earlier equations, by substitution eliminating the solved children. Graph equations cannot occur in this combination since their witnesses are unique. Any nonempty forest of \(u\) triple equations with nonzero coefficients has at least \(u+2\) leaf vertices: a component of \(u'\) edges has \(2u'+1\) vertices and total degree \(3u'\), hence at least \(u'+2\) leaves. Their coefficients cannot cancel. A three-term identity therefore uses a single previous triple. That triple cannot be the last candidate, since the parent triple was omitted and each row is read only once. Thus a further dimension is lost. Here the relevant repetitions are those visible within the retained paths. If the earlier occurrence of one child is absent from them, drop that equality and use the one-repetition count. This relaxation only enlarges the set of assignments. An alternative that counts both possibilities at once is given in \isec{counting-minimal-repetitions-using-completed-schur-triples}.

\textbf{Exceptional orbit.} Without repetitions \(v=m+1\), giving exponent \(1/2-h/2\). Requiring an external opposite, whether chosen or admissible, costs a further factor at most \(2\max(p^{1/3},a p^{-2/3})=N^{-1/6+o(1)}\) by the table. Fixing a singleton label loses a dimension and adds only \(p^{-1/3}\). An internal opposite pair can only involve two new slots, namely two triple children or a graph child and its witness. The extra relation is nonidentical: for a triple it either forces the parent zero or to be twice a child up to sign, and for a graph edge it does the same with its witness. This loses a dimension and adds at most \(p^{-2/3}\). In a simultaneous repetition and exceptional read the repeated label was already clean. The other new slot has no possible internal opposite, and even allowing a singleton cost without the dimension gain adds at most \(1/6\) to the repetition exponent. These estimates include the root alone.

\textbf{Doubling.} Append a doubling candidate to an ordinary path. A new endpoint has at most two possible values and costs one admissible probability, leaving exponent at most zero before a possible singleton gain \(1/6\). For a repeated endpoint the doubling relation is nonidentical because the vectors of root and free triple coefficients are nonzero with entries \(0,\pm1\), so neither can equal twice the other. This loses a dimension. A previously clean label cannot form an internal opposite pair.

All exponents are at most \(1/3\). Multiplying by \eqref{eq6}, summing the shapes and dividing by \(q=N^{1/2+o(1)}\) on \(\mathcal G\) gives the lemma. \(\square\)

\section{Returning to the original law}\label{coupling-and-the-endpoint}

\textbf{The finite law used for comparison.} For a fixed prefix \(s\), take the deck \(Q(s)\) and draw uniformly without replacement, skipping labels when they are no longer admissible. If the current selected set is \(t\supseteq s\), a fresh \(x\in Q(s)\setminus t\) is admissible exactly when no member of \(t\setminus s\) conflicts with \(x\) in the original graph at \(s\) and no distinct pair from \(t\setminus s\) forms a Schur triple with \(x\). Indeed an equation involving \(x\) and at most one new label is already a graph conflict or violates \(x\in Q(s)\). For any deck containing the current admissible set, the expected final payoff of scanning is the original expected final payoff. Induct on deck size. Inadmissible first draws give the unchanged payoff by induction. The average on admissible first draws gives that same payoff by the original uniform recursion. The empty deck is terminal. To see that a rank table gives the same scan, take any injective placement of the real labels into a common pool and any exchangeable law on distinct ranks. Each remaining label has the same mass of being earliest by swapping its slot with any other remaining slot. Conditional on the earliest label, swaps within the remaining deck preserve the restricted mass. Induction on the remaining draws now gives the uniform scan law, with no tie assumptions needed outside the support. In particular, the uniform law on injections into an equally large ordered pool is exchangeable.

There is also an exact order-based criterion for a correct answer to a real query. If \(S_*\) is the final set from a ranking \(r\), the state just before processing \(x\) is \(s\cup\{y\in S_*:r(y)<r(x)\}\). Applying the mixed update to this state gives the following certificate rule. A rejection needs a candidate all of whose children are earlier and certified accepted. An acceptance needs, in each candidate, either a child arriving no earlier than the query or an earlier child certified rejected. These rules use singleton candidates for graph edges and unordered pairs for triples. In particular a single failed child can dismiss a pair. Induction over the certificate proves correctness, and induction up the finite ranks supplies a certificate for either answer. They use the actual hypergraph with all exceptional constraints.

Let \(P_s(x)\) denote the resulting probability of selecting \(x\). Write \(T=|S_*|-|s|\) for the number of further choices. Linearity gives \(E[T\mid s]=\sum_{x\in Q(s)}P_s(x)\). In particular for a good prefix with \(q\le Q_{\max}\) and \(a_0\ge0\),
\[
 E[T\mid s]\le Q_{\max} a_0+\sum_{x\in Q(s)}(P_s(x)-a_0)_+.
\]

This identity reduces the continuation estimate to a comparison of root probabilities.

\textbf{Why the adaptive comparison preserves the law.} At fixed \(N\) and depth cutoff, all possible queries fit into a finite set of occurrence slots. Place these and all real slots in a common finite pool. Independent continuous clocks induce a uniform ranking of this pool, and the stopped algorithm uses only comparisons of ranks. Checking for a repeat precedes any second read. Represent the stopped search as a decision tree with each internal node asking for a clock and each leaf recording acceptance, rejection or abort. One assignment of node labels uses occurrence slots. The other uses real slots. Each assignment is injective along every root-to-leaf path, although the second need not be injective on the whole tree.

For any exchangeable weight on clock tables the two transcript laws agree. At a query, swap its two proposed slots in the second assignment. Both are fresh, so this permutation preserves the previously conditioned weight. The slots now coincide. Split by their common value and recurse. The restricted weight remains invariant under swaps of unused slots. Induction proves equality of the expected value of every leaf payoff.

On each real ranking use the full real acceptance decision and the stopped decision, recording an abort as a zero reference decision. They agree when there is no abort. The stopped success mass and abort mass equal their counterparts on the independent occurrence slots. On the latter slots stopped success is contained in acceptance in the infinite independent tree, after filling the remaining clocks independently. Thus the stopped reference satisfies the same upper bound as the full reference, even though the laws on abort can differ.

Equivalently, reveal independent occurrence clocks in the order of Section~\ref{testing-a-pair-by-a-race}. Assign each fresh real label the same clock at its first read. On failure of the comparison complete the remaining real clocks independently. This gives the correct real marginal since each request for a fresh clock is determined by the prefix and earlier reads. On success, every initialized list has exactly the real constraints relevant to the query. The parent edge or triple contains a later vertex and cannot block the child. Descending induction identifies the real and independent answers. An exceptional root can simply cost one.

\lead{Proof of Theorem~\ref{th:main}.} Set \(T=0\) if step \(j\) was never reached. For a fixed prefix in \(\mathcal G\), the acceptance probability of a uniform root equals the conditional expectation of \(T/q\). For each residue, its acceptance indicator in the real process is at most its indicator in the independent tree plus the indicator of an aborted comparison. Write \(D_s\) for the probability of exceeding the depth bound from a uniform root at a good prefix \(s\). By Lemma~4, averaging over the independent root clock gives
\[
 \frac{1}{q}\,\mathbb E[T\mid s]
 \le \frac1q\sum_{x\in A}\frac{a_x(d)}{d} + F_s+D_s
 \le (1+o(1))\frac{\log(1+d)}{d}+F_s+(1+d)^{-30}.
\]
Here \(F_s\) includes exceptional roots. Its bound in Lemma~5 holds on average, so we first multiply by \(q\le(1+o(1))Np\) on \(\mathcal G\) and then take expectations. Since \(Np=N^{1/2+o(1)}\), this gives
\[
 E[\mathbf1_{\mathcal G}T]
 \le (1+o(1))Np\,\frac{\log(1+d)}{d}
   +N^{1/3+o(1)}+O(Np\,d^{-30})
 =o(\sqrt{NL}).
\]

Indeed \(Np/d=N/(3j)\), \(\log(1+d)=O(r)\), and \(r=o(L)\). The first term divided by \(j\) is therefore \(O(r/L)=o(1)\), and the two error terms divided by \(j\) also vanish. Markov's inequality and \(\Pr(\mathcal G^c)=o(1)\) imply \(T=o_P(\sqrt{NL})\). Since the process reaches \(j\) on \(\mathcal G\) and \(j/\sqrt{n\log n}\to\sqrt{2/3}\), this gives the conclusion. \(\square\)

\clearpage
\appendix
\section{Quantitative bounds before the cutoff}\label{app:prefix}
This appendix supplies explicit finite forms of the trajectory estimates. A \emph{guard} is a condition on a state at a specified step. Restricted expectations include the indicator that the specified guards hold. In particular, a bound for a first failure requires the guards only at earlier steps.

The first four subsections control prescribed selections and the auxiliary counts of Section~2. The next four give the error terms of Section~3. The trace estimate starts in \isec{elementary-trace-criterion-used-in-lean} and the induction of Section~5 is quantified from \isec{the-tracked-drift-on-the-varying-ordinary-set} onwards. Names in typewriter font identify formal statements. Appendix~\ref{scope-and-reproducibility} links the main steps to source files.

\subsection{A finite bound with all choice times summed}\label{a-finite-bound-with-all-choice-times-summed}

Here is an alternative proof of the probability table in Section~2 with a smaller constant for two selected labels. The argument is formalized in \nolinkurl{Protected.OrbitGuard.probability}. Let \(X\) be required selected and \(Y\) required admissible at time \(j\). Set \(U=X\cup Y\), \(M=(-U)\setminus U\), and take \(h\ge 2|U|\). Write \(p_i=e^{-3\tau_i}\) with \(\tau_0=0\), \(0\le\tau_{i+1}-\tau_i\le\Delta\). For a set \(L\) of pending labels define
\[
 b(L,S)=\sum_{y\in L}
 \begin{cases}
  2 & -y\in L,\\
  1 & -y\notin L,\ -y\in S,\\
  3 & \text{otherwise}.
 \end{cases}
\]

Assume throughout the guarded pre-states \(q_i>0\), \(\log q_i\ge\log N-3\tau_i-\delta\) and, for every \(L\subseteq Q_i\) of size at most \(h\), that the probability that at least one element of \(L\) leaves \(Q_i\) on the next transition is at least \(b(L,S_i)(\tau_{i+1}-\tau_i)-\epsilon_i\), where \(\epsilon_i\ge0\). Set \(\nu=-\log N+\delta+3h\Delta\). Then the probability of the requested statuses with the guards imposed is at most
\[
 j^{|X|}\exp\left(\sum_{i<j}\epsilon_i+|X|\nu+
 (3|X|-b(U,\varnothing))\tau_j\right)
 \left(1+j\exp(\nu+2\tau_j)\right)^{|M|}.
 \tag{1a}\label{eq1a}
\]

First fix \(R\subseteq M\) such that \(R\) is also required selected and \(M\setminus R\) must never be selected. Put \(X'=X\cup R\). At step \(i\) let \(r=|X'\setminus S|\), \(L=(X'\setminus S)\cup Y\), and \(b=b(L,S)\). Give zero value to states violating the exclusion or with \(L\not\subseteq Q\). Such states cannot recover. Otherwise use the comparison function
\[
 V_i=(j-i)^r \exp(r\nu+b\tau_i+(3r-b)\tau_j).
\]

At \(i=j\), interpreting \(0^0=1\), this dominates the event indicator. On a viable transition selecting no required label, \(b\) is unchanged because every still relevant opposite is accounted for. The chance of surviving this step is at most \(\exp(\epsilon_i-b(\tau_{i+1}-\tau_i))\). On choosing a required label, \(r\) drops by one and \(b\) drops by at most three. In fact a removed label with its opposite still pending contributes two and lowers the opposite's contribution by one. All other removals cost at most three. Consequently the extra exponential factor of a prescribed choice is at most \(\exp(b(\tau_{i+1}-\tau_i)-3\tau_{i+1}-\nu)\), which after multiplication by \(1/q_i\) is at most \(e^{\epsilon_i}\). The \(r\) possible choices are absorbed simultaneously by \[
 n^r+r n^{r-1}\le(n+1)^r,\qquad n=j-i-1,
\] where the second term is zero for \(r=0\). This proves the one-step comparison \(\mathbb E_i V_{i+1}\le e^{\epsilon_i}V_i\). Iteration over guarded transitions is \nolinkurl{Protected.Control.interval}.

Each additional selected member of \(M\) increases the initial coefficient by one since it completes a new opposite pair. It therefore contributes exactly \(j\exp(\nu+2\tau_j)\) to the bound. Summing over the subsets \(R\) gives \eqref{eq1a}. For \(\tau_i=i^2/(2N)\) the leading hazard is \(bi/N\) up to \(b/(2N)\). The logarithmic errors used in \eqref{eq1} absorb this correction. In particular both selected members of an opposite pair cost at most \(a^2p^{-2/3}\) before errors, improving the earlier bound by a factor of two.

\subsection{Recovering the union hazard from local rows}\label{recovering-the-union-hazard-from-local-rows}

Write \(P_x=Q\cap(x+S)\), \(F_x=Q\cap(x-S)\) and \(t=q(\tau_{i+1}-\tau_i)\). The following are sufficient pointwise inputs for the hazard assumption of \eqref{eq1a}.

\begin{itemize}
\tightlist
\item
  Every nonzero target has at most \(B_0\) ordered representations of either sign by distinct selected labels.
\item
  For all \(x\in Q\), \(|P_x\cap F_x|\le V\). This includes at most one extra singleton witness compared with the statistic \(V_x\).
\item
  For \(x=-x\) in \(Q\), \(|P_x|+|F_x|\ge2t-a_0\). For \(x\ne-x\) in \(Q\), \(|F_x|\ge t-a_0\), and if \(-x\notin S\) also \(|P_x|+|P_{-x}|\ge2t-a_0\).
\end{itemize}

Here \(V,a_0\) are nonnegative. For distinct \(x,y\) any intersection between a \(P\) or \(F\) row at \(x\) and one at \(y\) costs at most \(B_0+2\). Mapping the common endpoint to its witness gives a sum or difference representation at \(\pm(x-y)\). A repeated witness solves a doubling equation with at most two solutions. Thus the intersections of \(P_x\cup F_x\) and \(P_y\cup F_y\) cost at most \(4(B_0+2)\). The real danger set of \(x\) lies in the union of those bands at \(x,-x\) with at most four extra labels for doubling and \(x\) itself. Consequently nonopposite distinct labels have joint danger at most \(I=16(B_0+2)+8\).

Within a sign orbit, use \(P_x\cup F_x\cup P_{-x}\) at a single ordinary label and \((P_x\cup F_x)\cup(P_{-x}\cup F_{-x})\) at an opposite pair. Each is contained in the corresponding danger set. Removing the overlaps costs at most \(A=2a_0+V+4(B_0+2)\) per label, including the row errors. The singleton and selected-opposite cases follow by dropping unused terms. Adding whole sign orbits one at a time gives \[
 |\operatorname{danger}(S,L)|\ge b(L,S)t-|L|A-|L|^2 I/2.
\] Hence it suffices that \(hA+h^2I/2\le q\epsilon_i\). These bounds hold over composite moduli and are formalized in \nolinkurl{Protected.RepCap.danger_inter}, \nolinkurl{Protected.ArithmeticRows.local_rows}, \nolinkurl{Protected.LocalRows.aggregate} and \nolinkurl{Protected.orbitGuard_of_rows}.

\subsection{Explicit price for a first auxiliary failure}\label{explicit-price-for-a-first-auxiliary-failure}

The finite version of \hyperlink{lemma1}{Lemma~1} is proved in \nolinkurl{Auxiliary.Witness.first}. At time \(j\) write \(k\) for the capacity of the orbit estimate \eqref{eq1a}, take \(6h\le k\) and \(\nu=-\log N+\delta+3k\Delta\). For \(m\ge h\) put \[
 P_j(m,d,c)=\frac{(3N)^h j^{hd}}{(m+1-h)^h}
 \exp\left(\sum_{i<j}\epsilon_i+hd\nu+(3hd-hc)\tau_j\right)
 (1+j e^{\nu+2\tau_j})^{3h}.
\] The following table uses the exact statistics in the Lean budgets. The parameter \(m\) may differ between rows and between observation times. A bound in the last column fails at this time with probability at most \(P_j(m,d,c)\) on paths satisfying the pre-state guards.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{.34\linewidth}
  >{\raggedright\arraybackslash}p{.155\linewidth}
  >{\raggedright\arraybackslash}p{.14\linewidth}
  >{\raggedleft\arraybackslash}p{.035\linewidth} >{\raggedleft\arraybackslash}p{.035\linewidth} >{\raggedleft\arraybackslash}p{.16\linewidth}@{}}
\toprule\noalign{}
Statistic & Required selected labels & Required available labels & \(\!d\) & \(\!c\) & Upper bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\lvert Q\setminus A\rvert\) & \(-y\) & \(y\) & 1 & 4 & \(54m_Y+2\) \\
\(\lvert P_x\cap F_x\rvert\) & \(\pm(y-x)\) & \(y\) & 2 & 7 & \(54m_V+4\) \\
\(K_x\) & \(-y\) & \(y,z\) & 1 & 7 & \(54m_K+12\) \\
\(\lvert\{y\in Q:f(y)\in S\}\rvert\), \(f(y)=\pm(2y+x)\) & \(f(y)\) & \(y\) & 1 & 6 & \(54m_W+10\) \\
\end{longtable}
\endgroup

The first row adds self-opposite available labels to the original \(Y\). The second allows self-opposite witnesses in the overlap. For the fourth we vary \(x\) over all residues and use both signs. In particular the union used to count missing births in \isec{jump-and-variation-bounds-for-the-stopped-ordinary-coordinates} has size at most \(3(54m_W+10)\), as verified in \nolinkurl{Counts.doubled_mask}.

Discard witnesses involving self-opposite labels. There are at most two such labels, giving the exceptions in the first two rows by translation. The third row uses ordered pairs in the link and either endpoint has at most three partners. In the fourth row there are at most two exceptional inputs and four preimages of exceptional outputs. The internal coincidences \(y=\pm f(y)\) add at most four more, by equations of coefficients one and three. For the other rows any remaining internal coincidence contradicts membership or distinctness.

In each remaining witness there are \(d\) distinct selected labels and at most three labels in total. Their initial coefficient in \eqref{eq1a} equals \(c\). Any label occurs in at most nine witnesses for fixed root and sign, by the link bounds or the doubling equation. Counting both signs of each of three labels gives at most 54 conflicts, including the witness itself. For \(h\) pairwise nonconflicting witnesses both the selected count and the initial coefficient add exactly. The number of missing opposites is at most \(3h\). Thus \eqref{eq1a} and the power form of the matching estimate give the stated price, since there are at most \(3N\) candidates. This is \nolinkurl{Witness.Regular.tail}.

At a horizon \(n_0\) suppose the guards imply \(q>0\) and all active row errors and logarithmic errors are bounded by one. Use \(U=(3n_0/\sqrt N+1)/\sqrt N\) in the representation estimate. The case split on selected roots is verified in \nolinkurl{Auxiliary.full_link_bound}. A price for the first auxiliary failure through \(n_0\) is therefore \[
 \sum_{j=0}^{n_0}\left[2N e^{-B_0+e^2n_0U}
 +P_j(m_Y,1,4)+N\left(P_j(m_V,2,7)+P_j(m_K,1,7)+2P_j(m_W,1,6)\right)\right].
\] The guard at the observation time is omitted by \nolinkurl{Auxiliary.observed}. Requiring also that the observed state be legal and of size \(j\) adds zero to the price, by induction from the nonempty pre-state choice sets. The theorems \nolinkurl{Witness.initial} and \nolinkurl{Witness.restart} insert this expression directly into the restart inequality of \isec{a-finite-restart-inequality}.

\subsection{One choice of integer thresholds and a uniform bound}\label{one-choice-of-integer-thresholds-and-a-uniform-bound}

We give sufficient inequalities for the first-failure bound. In this paragraph \(n_0\) denotes the horizon, \(a\in[0,1]\) is a uniform upper bound for the maximum \(H_i\) of the absolute log error and all active sums \(|u|+|z|\), and \(R\) is the terminal logarithmic gap. Use \(\tau_i=i^2/(2N)\) and \(k=6h\). For each of the four rows with parameters \(d,c\) take \[
 D_j(d,c)=Nj^d e^{-d\log N+(3d-c)\tau_j},
 \qquad m_j=h+\left\lceil e^{R/1500}D_j(d,c)\right\rceil .
\] For \(d=1\) the scale equals \(j e^{(3-c)\tau_j}\). For the second row \(D_j(2,7)=2\tau_j e^{-\tau_j}\le2\). In particular the overlap cap may always be replaced in upper estimates by \(V=54(h+2e^{R/1500}+1)+4\). At the orders \(h=\lceil10^5 L/R\rceil\) these choices fit inside the loose auxiliary envelopes of \hyperlink{lemma1}{Lemma~1} for large \(N\). The numerical argument here uses the integer thresholds themselves throughout, also for \(j=0\).

Put \(q_*=\exp(\log N-3\tau_{n_0}-a)\), \(\Delta=n_0/N\), and \[
 \lambda=\frac a{\sqrt N}+\frac3{2N},\qquad
 E=2k\lambda+\frac{k(V+4(B_0+2))+k^2(16(B_0+2)+8)/2}{q_*}.
\] On the pre-state guards assume \(H_i\le a\) and the integer caps. If \(a<\log N-3\tau_{n_0}\) then \(q_i\ne0\) since the logarithmic coordinate has magnitude at most \(a\) (the formal model defines \(\log 0=0\)). Thus \(q_i\ge q_*\). Each active row has weighted crossing count at least \(3q_i(\tau_{i+1}-\tau_i)-q_i\lambda\). Indeed \(3(\tau_{i+1}-\tau_i)=3i/N+3/(2N)\). The three active types needed for the previous union estimate are available according to whether the root is self-opposite and whether its opposite has been selected. Consequently \eqref{eq1a} applies with \(\epsilon_i=E\), \(\delta=a\). These steps are verified by \nolinkurl{Auxiliary.tight.arithmetic} and \nolinkurl{Auxiliary.Status.guard}.

Suppose \(N\ge14\), \(n_0\le N\), \(R\ge10^5\) and \[
\begin{aligned}
 B_0&\ge e^2 n_0 U+40L,& hR&\ge10^5L,\\
 a+3k\Delta&\le2,& n_0 e^{-L+2+2\tau_{n_0}}&\le1,
 & n_0 E&\le hR/10^4.
\end{aligned}
\] Writing \(P_j=e^{jE}r_j^h\), each of the four ratios is bounded by \[
 r_j\le 24e^4\frac{D_j(d,c)}{m_j+1-h}\le e^{-R/2000}.
\] Indeed each of the three missing-opposite factors costs at most two and \(d\le2\). This gives \(P_j\le N^{-40}\). Summing the displayed first-failure price gives at most \((n_0+1)(1+6N)N^{-40}\le N^{-37}\). The proofs \nolinkurl{Witness.Scales.failure} and \nolinkurl{Witness.Scales.guarded} use the actual process. In \nolinkurl{Witness.start} and \nolinkurl{Witness.advance} the guards keep the earlier tighter error threshold through the chosen restart time and allow a weaker uniform threshold afterwards. The price \(N^{-37}\) replaces the auxiliary probability at every extension satisfying these scalar inequalities.

\subsection{The logarithm of the available count}\label{finite-log}
If \(q>0\) and \(|A_x|/q\le\delta\le1/2\) for every available \(x\), put \(z_x=|A_x|/q\). Then
\[
 -z_x-2\delta^2\le\log(q'/q)=\log(1-z_x)\le-z_x,\qquad
 |E_i\Delta\log q+\bar g|\le2\delta^2.
\]

Apply \(\log u\le u-1\) to \(1-z_x\) and its reciprocal. This is verified in \nolinkurl{log_remainder} and \nolinkurl{log_drift}. The bound \(|\Delta\log q|\le2\delta\) also gives, for either sign, a crossing probability at level \(b>0\) for the centered partial sums through \(k\) guarded steps of at most \(\exp(-b^2/(16k\delta^2+8b\delta))\) when \(\delta>0\), by \nolinkurl{log_deviation} and Section~\ref{growing-the-controlled-interval}. The unnormalized analogue \nolinkurl{open_deviation} uses the deterministic jump cap \(3k+4\) until termination.

\subsection{Explicit conditional-mean bounds for the ordinary rows}\label{explicit-conditional-mean-bounds-for-the-ordinary-rows}

For ordinary admissible \(x\) write \(D=D_{2,x}\), \(H=2D_{3,x}\), and let \(M_x\) count \textbf{ordered} pairs in the inside link which are already in conflict. Let \(K_x\) count inside ordered pairs whose first endpoint has its opposite in \(S\). Write \(B_0\) for the representation cap, \(V\) for the opposite overlap cap and \(0\le\delta\le1/2\) for an upper bound on every one-point removal probability. Put \[
 C=V+7(B_0+2)+3,\quad
 T=\sqrt N(C+4)/q,\quad
 W=|Q\setminus A|\sqrt N\delta/|A|,\quad
 F=2T+W.
\] Define the centered discrepancy \[
 f_y=\sqrt N(\bar g-g_y)+\mathbf1_A(y)(u_y-\mu).
\] Its sum on \(Q\) vanishes. On \(A\) it differs from the constant \(\sqrt N\bar g-3i/\sqrt N-\mu\) by at most \(T\) because \(|qg_y-D_{2,y}|\le C+4\). Elsewhere it has magnitude at most \(\sqrt N\delta\). Thus the constant has magnitude at most \(T+W\), and \(|f_y|\le F\) on \(A\). The crossing row has at most \(C\) exceptional endpoints by subtracting the simple degree. At most \(K_x+6\) ordered inside pairs have exceptional second endpoint by reversal. The sum of the common removal probabilities over ordered inside pairs is at most \[
 U=H(16(B_0+2)+8)/q +4\delta.
\] Indeed on an opposite pair \((y,-y)\), the link relation at a nonzero root forces \(2y=\pm x\), with at most four possibilities in total.

The expected absolute changes of \(D,H\) are at most \(A_1=H/q+\delta D\), \(A_2=2\delta H\). For the first bound, a crossing indicator currently equal to one is lost with probability at most \(\delta\). A new crossing can appear only from an inside ordered pair with first endpoint chosen. For the second bound use the union of the two removal events. Consequently use the Taylor bounds \[
 R_1=12\delta(A_1+D\delta)/q,\qquad R_2=12\delta(A_2+H\delta)/q^2 .
\] All hypothetical unfrozen increments have absolute bounds \(J_u=\sqrt N(3D+6)/q+3/\sqrt N\) and \(J_z=5NH/(2q^2)\) since \(D'\le D+3\), \(H'\le H\), \(q'\ge q/2\). Only the two choices \(\pm x\) can incur a pre-choice freeze. These coarse \(J\) bounds are used just for the cost of skipping those choices.

With this notation upper bounds for the three absolute remainders in \eqref{eq2} are \[
\begin{aligned}
 E_u &=\sqrt N(R_1+M_x/q^2)+(DF+C\sqrt N\delta)/q+2J_u/q,\\
 E_z &=N(R_2+U/q^2)/2+\sqrt N(HF+(K_x+6)\sqrt N\delta)/q^2+2J_z/q,\\
 E_q &=2\delta^2+(T+W)/\sqrt N+3/(2N).
\end{aligned}
\] To get these bounds use the exact ratio identities above. The birth term in the first identity counts \(H-M_x\) ordered pairs. The discrepancy term sums \(f_y\) over the crossing endpoints. In the second identity the two endpoint discrepancy sums agree by reversal, and the common removal terms retain coefficient \(N/(2q^2)\). For the last bound add the deterministic change \(3i/N+3/(2N)\) to the logarithmic estimate. The Lean statements \nolinkurl{Paths.u_drift}, \nolinkurl{Paths.z_drift}, \nolinkurl{Paths.LocalRows.errors} and \nolinkurl{Paths.LocalRows.log_bound} derive the bounds from the finite pre-state conditions. These formulas concern the ordinary link and the log coordinate.

\subsection{Jump and variation bounds for the stopped ordinary coordinates}\label{jump-and-variation-bounds-for-the-stopped-ordinary-coordinates}

The admissible endpoint of each crossing edge lies in the danger set of the root. On a choice \(y\ne\pm x\) a lost endpoint therefore lies in the intersection of the two danger sets. Each endpoint occurs at most three times in its link. With \(L_0=3(16(B_0+2)+8)\) this gives \(|\Delta D|\le L_0\), since there are also at most three births. A removed vertex destroys at most six ordered inside pairs, so \(|\Delta H|\le6\delta q\). Applying the Taylor inequality for the quotient and \(\delta\le1/2\) gives \[
 \left|\Delta(X/q^m)\right|\le 8(|\Delta X|+\delta|X|)/q^m\quad (m=1,2).
\] Define \(\Phi_u(a)=8\sqrt N(a+\delta D)/q+3/\sqrt N\) and \(\Phi_z(a)=4N(a+\delta H)/q^2\). Thus \(\Phi_u(L_0),\Phi_z(6\delta q)\) are valid bounds on the actual stopped increments. Their expected absolute values are at most \(\Phi_u(A_1),\Phi_z(A_2)\) by the preceding variation estimates, since replacing an increment by zero never increases its magnitude.

For completeness, \(M_x\) is at most \(3|W|+8\) for \[
 W=\{y\in Q:2y+x\in S\ \text{or}\ 2y-x\in S\ \text{or}\ x-2y\in S\}.
\] A sum or difference conflict must be in this list at the first endpoint because \(\pm x\notin S\). Each first endpoint has at most three partners. For the doubling case \(z=2y\), the link gives either \(3y=x\), \(y=x\) (excluded), or \(y=-x\). This costs at most four ordered pairs, with another four for reversal. The relevant Lean proofs are \nolinkurl{Paths.missed_count}, \nolinkurl{Paths.row_fall}, \nolinkurl{Paths.pair_fall} and \nolinkurl{Paths.TimeBudget.noise}.

\subsection{Extension to all four row types}\label{extension-to-all-four-row-types}

For any of the four rows, use its unweighted crossing count \(D\) and unweighted ordered inside count \(H\), then multiply the respective ratios by the table weight \(\lambda\). The leading drifts use \(2z/\sqrt N\) and the two centered sums as before, each sum multiplied by \(\lambda\) and restricted to that row. For \eqref{eq2} all exceptional endpoints are still set to the ordinary mean. The proof only assumes that the row is active, so it applies after closure as well.

In the displayed bounds for \(E_u,E_z\) keep \(T,W,F\) as before. In the crossing endpoint term replace \(C\) by \(3(3(B_0+2)+2)\). Indeed the arithmetic row has at most \(3(B_0+2)\) endpoints with selected opposites, at most two self-opposites, and multiplicity at most three. Take \(K_x\) from the full link. Multiply the first two terms of each error bound by \(\lambda\). For the skipped-choice terms use \(\Phi_u(D+3),\Phi_z(H)\) in place of \(J_u,J_z\), where both \(\Phi\) functions now multiply their quotient contributions by \(\lambda\), leaving the deterministic \(3/\sqrt N\) unchanged. In the reflection row the birth argument using \(W\) only needs \(x\notin S\), since the link requires \(y+z=x\).

The jump and variation estimates also apply with \(L_0\) replaced by \(L_0+3V\). For the only new nonfreezing case, a reflection row with choice \(-x\), a disappearing endpoint \(y\) has \(x-y\in S\). If \(y-x\in S\) as well, the overlap cap counts it. The other two possible witness conditions are \(y+x\in S\) and \(-x-y\in S\). Each has at most \(B_0+2\) solutions since \(2x\ne0\). The remaining choices cost at most four endpoints for doubling and equality. This is \nolinkurl{Auxiliary.reverse_intersection}.

The Lean proofs \nolinkurl{Auxiliary.Row.u_bound}, \nolinkurl{Auxiliary.Row.z_bound}, \nolinkurl{Auxiliary.Row.first_jump} and \nolinkurl{Auxiliary.Row.second_jump} apply to the four concrete choices of link, weight and deactivation rule. For deterministic upper bounds on the jumps and their products with the first absolute moments as in Section~\ref{growing-the-controlled-interval}, \nolinkurl{Auxiliary.Control.simultaneous} gives failure probability at most \(16N\exp(-b^2/(4V_*+4bJ))\) for either coordinate in any active row, by both signs and a union over at most \(4N\) rows. Here \(V_*\) denotes the sum of the variance caps.

\subsection{A trace criterion using only row means}\label{elementary-trace-criterion-used-in-lean}

Here and in the rest of the appendix, \(B\) when used as a matrix denotes the simple arithmetic adjacency on \(A\), divided by \(d_i\). Its entries use just the first three conflicts of Section~1. A doubling relation alone does not give an edge in \(B\). The transition rule and its deletion counts still include all doubling relations. Entrywise \(0\le B\le M/d_i\), so the same trace upper bound applies. Suppose \(A\ne\varnothing\) and the row sums of \(B\) belong to \([b,U]\), with \(b\ge0\). For even \(m=2h>0\) put \(X=\operatorname{tr}(B^m)-b^m\). The row sums of \(B^h\) are at least \(b^h\). Subtracting each row's mean removes squared Frobenius norm at least \(b^m\), leaving at most \(X\). Thus \(X\ge0\). On zero-sum inputs the action is unchanged, so \(\|B^h x\|_2^2 \le X \|x\|_2^2\). Cauchy--Schwarz and symmetry give \(E_j^2\le E_{j-1} E_{j+1}\) for \(E_j=\|B^j x\|_2^2\). If \(E_1>\delta^2 E_0\), all successive ratios exceed \(\delta^2\). Thus \(X\le\delta^m\) gives Euclidean contraction. For a guard \(G\) implying the row conditions, \nolinkurl{restricted_trace_guard} gives \[
 \Pr(G\cap\{X>\delta^m\})\le
 \frac{\mathbb E[\mathbf1_G\operatorname{tr}(B^m)]-b^m\Pr(G)}{\delta^m}.
\]

Let \(T\) precompose \(B\) with subtraction of the mean. Its infinity norm is at most \(2U\) and its Euclidean norm at most \(\delta\). For an integer \(s\ge2\) choose \(\xi>0\) and \(n_0\ge0\) with \((4U)^{s-2}\delta^2\le\xi^s\) and \(3|A|^{1/s}\le 2^{n_0}\xi\). In normalized norms split \(x\) at \(\mu=\xi\|x\|_s\) and then into \(n_0\) dyadic layers. The small part costs at most \(2U\mu\). Each layer \(y\) supported on \(r<|x|\le2r\) costs at most \(\mu\), since \[
 \|Ty\|_s^s\le (4Ur)^{s-2}\delta^2\|y\|_2^2
 \le (4U)^{s-2}\delta^2\|x\|_s^s.
\] Apply this to the centered input. With \(U=O(1)\), \(n_0=O(L)\) and \(\xi=L^{-5}\) the resulting factor \((2U+n_0)\xi\) suffices. The scale inequality follows for \(\delta=e^{-cr/(100m)}\) by increasing \(C_*\) as above. The proofs are \nolinkurl{Mixing.trace_contraction} and \nolinkurl{Protected.centered_from_trace}. The resulting \nolinkurl{bennett_of_expected_trace} uses this expected trace condition at the cutoff. The finite trace bound is proved below. Its use throughout the trajectory requires controlling bad times.

\subsection{Separating the principal walks before taking a limit}\label{separating-the-principal-walks-before-taking-a-limit}

In the formal version let \(H(x,z)=\{x+z,x-z,z-x\}\) as a set. For a terminal price \(f(X,Y)\) define \[
 W_0(X,Y;x,y)=[x=y]f(X,Y),\quad
 W_{m+1}(X,Y;x,y)=\sum_{z\ne x}\sum_{w\in H(x,z)}
 W_m(X\cup\{w\},Y\cup\{x\};z,y).
\] Write \(C_m(f)=\sum_x W_m(\varnothing,\varnothing;x,x)\). For the simple graph the set \(H\) suffices even if two expressions agree. At a realized state use the indicator \(f(X,Y)=[X\subseteq S,Y\subseteq A]\). Matrix multiplication gives \(d_i^m\operatorname{tr}(B^m)\le C_m(f)\) by induction on the walk length. Exchange the guarded expectation with every finite sum. We can replace each terminal indicator by \eqref{eq1a} with \(j=i,h\ge4m\), setting the price to zero if any \(y\in Y\) satisfies \(y=-y\), \(y\in X\), \(-y\in X\) or \(0\in X\). Denote this new price by \(\phi\). This proves \nolinkurl{Protected.OrbitGuard.trace_bound}.

Call a request principal when \(|X|=|Y|=m\), \(|X\cup Y|=2m\) and \(X\cup Y\) contains no opposite pair, including self-opposites. Write \(R_m=C_m(\phi\mathbf1_{\rm nonprincipal})\). The precise upper bound for \(d_i^m E[\mathbf1_{G_i}\operatorname{tr}(B^m)]\) is \[
 U_m=(3N)^m i^m\exp\left(\sum_{a<i}\epsilon_a+m\nu-3m\tau_i\right)
   (1+i\exp(\nu+2\tau_i))^{2m}+R_m .
\] In the principal contribution the last edge must return to the start, so there are at most \(N^m3^m\) choices. These statements are \nolinkurl{Protected.cycles_split} and \nolinkurl{Protected.OrbitGuard.trace_interval}. Thus at the endpoint \nolinkurl{bennett_of_cycles} uses the explicit bound \((U_m/d_i^m-b^m\Pr(G_i))/\delta^m=o(1)\) in place of an assumption on random matrices. Here \(b\) denotes the lower bound for normalized row sums in the elementary criterion. We now bound the deterministic remainder.

\subsection{Explicit remainder bound for the simple graph}\label{explicit-remainder-bound-for-the-simple-graph}

Here are the constants in the formal count. In this paragraph write \(b=3\tau_i/\log N\), let \(g>0\) satisfy \(b+g\le 1/2\) and \(mg\ge4+4g\), and assume \[
 i>0,\qquad \log i+\nu\ge-\tfrac12\log N,\qquad i e^{\nu+2\tau_i}\le1 .
\] All hold on the interval of \hyperlink{lemma3}{Lemma~3} with \(g=r/L\) for large \(N\). Let \(F_m\) be the principal price, i.e.~the first term in \(U_m\) divided by \((3N)^m\), and set \(K_m=(1+3m)(6m+6)^m\). Then \[
 U_m\le F_m N^m\left(3^m+(m+1)^2 K_m e^{-g\log N}\right).
 \tag{4a}\label{eq4a}
\]

To check this directly, let \(l,k\) count the nonsingleton sign orbits represented in \(X,Y\). For any finite set \(Z\), its initial coefficient is \(|Z|+|Z\cup(-Z)|\). On a possible request, \(X,Y\) have disjoint sign orbits. Their combined coefficient is therefore at least \(|X|+2l+3k\). Factoring \((i e^{\nu+2\tau_i})^{|X|-l}\le1\) out of \eqref{eq1a} gives \[
 \phi(X,Y)\le i^l e^{\sum_{a<i}\epsilon_a+l\nu-3k\tau_i}
             (1+i e^{\nu+2\tau_i})^{2m}.
\] Multiply by \(N^D\) and divide by \(F_m N^m\). The logarithm of the ratio is at most \((D-(m+l)/2+b(m-k))\log N\le-g\log N\) by the same two cases as in \hyperlink{lemma3}{Lemma~3}.

For fixed \(k,l\), the number of walks is at most \(K_m N^D\). To see the constant in the deletion argument, let the allowed witnesses be the signed representatives of a fixed set of at most \(m\) orbits together with all self-opposites. At most two residues are self-opposite, so the count of steps using these witnesses has both row and column sums at most \(C=6m+6\). In particular the total number of length-\(a\) allowed paths ending at a fixed vertex is at most \(C^a\). Let \(H_a\) bound the count for fixed endpoints with at most one exceptional edge. The first step is either allowed or exceptional. In the latter case sum over the next vertex using the preceding column bound and at most three expressions per edge. Hence \(H_0\le1\) and \(H_{a+1}\le C H_a+3 C^a\), giving \(H_m\le K_m\). When \(2l>m\) some orbit can be omitted from the palette while using at most one exceptional step. Formally, sum the number of missed steps over all single omissions. A step contributes to at most one omission, so this sum is at most \(m\). These are \nolinkurl{Protected.one_gap}, \nolinkurl{Protected.route_gap} and \nolinkurl{Protected.shape_count}. Combining the price and the count over at most \((m+1)^2\) pairs proves \eqref{eq4a}, in \nolinkurl{Protected.charge_bound} and \nolinkurl{Protected.OrbitGuard.moment}.

\subsection{Weighted bad times on one trajectory}\label{weighted-bad-times-on-one-trajectory}

In the simple-graph version of \eqref{eq4}, let \(B_i\) denote the normalized adjacency matrix at time \(i\), \(a_i\) the lower row bound on the guard, \(m_i\) a positive even integer and \(\delta_i>0\) the contraction threshold. Write \(T_i\) for the right side of \eqref{eq4a} divided by \(d_i^{m_i}\) and \(\pi_i=\Pr(G_i)\). Count a time as bad if the guard has already failed, or if the trace excess \(\operatorname{tr}(B_i^{m_i})-a_i^{m_i}\) exceeds \(\delta_i^{m_i}\). The finite inequality is \[
 \Pr\left(\sum_{i\in D}\omega_i\mathbf1_{\rm bad}>1\right)
 \le \sum_{i\in D}\omega_i
   \left(1-\pi_i+\frac{T_i-a_i^{m_i}\pi_i}{\delta_i^{m_i}}\right)
 \qquad(\omega_i\ge0).
\] Here \(D\) is any finite set of observation times inside the horizon. The same stream of states is used throughout. The proof takes expectations of the pointwise upper bound by the weighted sum, identifies each guarded marginal with the restricted transition average, and applies the trace criterion. In Lean these steps are \nolinkurl{Paths.expect_restricted}, \nolinkurl{Paths.weighted_bad} and \nolinkurl{Paths.weighted_trace}. For the endpoint \nolinkurl{bennett_of_moments} uses the same scalar excess at the cutoff together with the guard probability, degree and mesh conditions and \eqref{eq11}.

\subsection{The tracked drift on the varying ordinary set}\label{the-tracked-drift-on-the-varying-ordinary-set}

Here is the norm estimate used for the two frozen copies of Section~5. At any one pre-state write \(L_{xy}\) for the number of \(a\in S\) with \((a,y)\in\operatorname{link}(x)\), and \(P_{xy}\) for the number of \(a\in Q\) satisfying the same condition. Restrict \(x,y\) to \(A\). Both matrices are symmetric by exchanging \(x\) and \(y\). Their row sums are at most \(D_{2,x}\) and \(2D_{3,x}\). For a vector \(u\) let \(\bar u\) be its restriction to \(A\) minus its current mean there. Put \(F=L\bar u\), \(H=P\bar u\), extended by zero off \(A\). These are the exact sums over the active links after centering, since each exceptional endpoint takes the mean. In particular there is no division by an empty link.

With \(B\) the simple adjacency divided by \(d\), \(L-dB\) is symmetric and entrywise nonnegative. The row bound of \nolinkurl{RepCap.graph_error} gives row sums at most \(V+7(B_0+2)+3\) if \(B_0\) is the representation cap and \(V\) bounds the opposite overlap. On a good step take \(D=d\gamma+V+7(B_0+2)+3\), where \(\gamma\) is the centered graph bound from the elementary trace criterion. On a bad step use any positive upper bound for \(D_2\). Write \(E\) for a positive upper bound for \(2D_3\). The row and column inequality gives \(\|F\|_s\le2D\|u\|_s\) and \(\|H\|_s\le2E\|u\|_s\), in the ambient norm. This includes the cost of centering.

Consequently the two leading drifts in \eqref{eq2} on the frozen copies are \(2\mathbf1_A z/\sqrt N-F/q\) and \(-\sqrt N H/q^2\). The sum of their norms is bounded by \((\|u\|_s+\|z\|_s)\) times \[
  2/\sqrt N+2D/q+2\sqrt N E/q^2.
\] Suppose this factor is at most \(r_i\) on good steps and at most \(r_i+K\omega_i\) on bad steps, all coefficients nonnegative. If the sum of the two norms of the cumulative sources is at most \(B_*\) at every prefix of the interval, and the total bad weight is at most one, the terminal norm sum is at most \(B_*\exp(\sum r_i+K)\). Here the cumulative source is the current vector less the sum of leading drifts, including initial values and all stochastic and deterministic errors. These statements are \nolinkurl{Protected.RepCap.row_norm_mixed}, \nolinkurl{Paths.DriftRows.drift} and \nolinkurl{Paths.trajectory_gronwall}. The following result reduces control of the sources to one-step bounds.

\subsection{A maximal bound for the actual ordinary coordinates}\label{a-maximal-bound-for-the-actual-ordinary-coordinates}

Define \(\Delta^*X_v\) for \(X=u,z\) by taking the one-step difference if \(v\in A\) before the choice and \(\pm v\) are both unselected afterwards, and zero otherwise. This gives the pre-choice freeze at deactivation and keeps a last change at closure. For a restart at \(o\) initialize the copies on \(A_o\) at their actual values and off \(A_o\) at zero, then add these increments. The sets \(A_i\) are decreasing. Consequently the copies agree with the actual coordinates on every current \(A_i\). The leading drifts computed from the copies and from the actual state therefore coincide.

Suppose that on guarded pre-states each such increment has magnitude at most \(J_i\le J\) and \(J_i E_i|\Delta^*X_v|\le v_i\), where \(\sum_{i<o+n} v_i\le V_*\). Assume the conditional means at step \(o+i\) differ from the two leading drifts by at most \(e_i\) per coordinate, and impose the degree, moment and growth conditions above. In the next display use the \textbf{normalized} ambient norm. With probability of failure at most \[
 4N \exp\left(\frac{-b^2}{4V_*+4bJ}\right)
 +\sum_{i\in[o,o+n)} \omega_i
 \left(1-\pi_i+\frac{T_i-a_i^{m_i}\pi_i}{\delta_i^{m_i}}\right),
\] the following implication holds simultaneously for \(0\le j\le n\). If \(|u|+|z|\le I\) on \(A_o\) and the guards held at all times strictly before \(o+j\), then on \(A_{o+j}\), \[
 |u|+|z|\le N^{1/s}\,2\left(I+2b+\sum_{i<j}e_i\right)
               \exp\left(K+\sum_{i<j} r_i\right).
\] Indeed each centered sum from the restart is the difference of two partial sums from zero. This costs \(2b\) on the event from the maximal inequality. Apply the preceding norm estimate to the resulting source bound and pass from the normalized norm to coordinates. The Lean theorems \nolinkurl{Paths.expect_reaches}, \nolinkurl{Paths.noise_union}, \nolinkurl{Paths.copies_agree} and \nolinkurl{Paths.ordinary_maximal} include the guards on the actual stream. In particular the last update can carry the process outside the guard. The theorem \nolinkurl{Paths.ordinary_of_local_counts} supplies the same bound with the drift and increment hypotheses replaced by the static counts and scalar inequalities in \isec{explicit-conditional-mean-bounds-for-the-ordinary-rows}--\isec{extension-to-all-four-row-types}.

\subsection{A finite restart inequality}\label{a-finite-restart-inequality}

Write \(P_i\) for the old guards through time \(t=o+j\), \(G_i\) for the new guards through \(n\ge t\) and \(A_i\) for auxiliary conditions, distinct from the set of ordinary vertices. Write \(\ell(P,t)\) for the probability that some \(P_i\) fails by time \(t\). Define \[
 F(G,A,n)=\Pr(\exists i\le n:\ \forall l<i,\ G_l(S_l),\quad A_i(S_i)\text{ fails}).
\] This event does not impose \(G_i\) at the observation time. Let \(H_i\) denote the maximum of \(|\log |Q_i|-\log N+3i^2/(2N)|\) and the values \(|u|+|z|\) over all active rows of all four types. The row maximum is taken with zero adjoined. Assume \(\ell(P,t)\le p_*\) and that \(P_o\) implies \(H_o\le I\). Let \(a\ge0\) dominate every ordinary coordinate bound in the preceding display, including its value at the restart. Write \(\Delta\) for the displayed ordinary failure price with each \(1-\pi_i\) replaced by \(p_*\). This replacement follows from monotonicity of the failure probability. Then the old guards strengthened by the ordinary bound \(a\) from \(o\) through \(t\) have failure probability at most \(p_*+\Delta\).

Use the all-row and logarithmic budgets under \(G\). Let \(V,J\) be their common upper bounds on cumulative variation and raw jump, \(b>0\) the noise threshold, and \(\eta_i\) the common conditional bias cap. Set \[
 B=2b+\sum_{i<n}\eta_i,\quad
 f_i=\frac{2(3i/\sqrt N+1)+10}{\sqrt N},\qquad
 g_i=2/\sqrt N+f_i .
\] On the simultaneous noise event for these coordinates, ordinary bounds through time \(t-1\) give, provided that \(G\) holds strictly before \(t\), \[
 Z=I+B+10ja/\sqrt N,\qquad
 H_t\le U=\max\left\{ I+2B+\sum_{o\le i<t}(2Z/\sqrt N+f_i a),\
                        I+B+ja/\sqrt N \right\}.
\] Indeed the \(z\) drift uses only the centered ordinary values and is bounded by \(10a/\sqrt N\). Use \(Z\) for \(|z|\) when summing the first equation. The last term in the maximum follows by summing the logarithmic drift. This argument only uses rows active at the time being bounded, since these were active at every earlier time. On a further interval of length \(m=n-t\) put \[
 D=(U+2B)\exp\left(\sum_{t\le i<n} g_i\right),\qquad
 X(t,m,U)=\max\{D,U+B+mD/\sqrt N\}.
\] The absolute drift inequality gives \(D\) for the rows by Gronwall, then the logarithmic estimate gives \(X\). Both estimates include a possible first failing state.

Assume \(P_i\) implies \(G_i\) for \(i<t\), and for every \(t\le i\le n\), \(A_i\) together with \(H_i\le X(t,n-t,U)\) implies \(G_i\). By considering the first failing guard we obtain \[
 \ell(G,n)\le p_*+\Delta+F(G,A,n)
       +(16N+2)\exp\left(\frac{-b^2}{4V+4bJ}\right).
\] For the initial stage use \(X(0,n,I)\) and omit \(p_*+\Delta\). The two extra terms in the noise multiplicity cover both signs for the logarithm. At step \(i\) the logarithmic jump has its own upper bound \(l_i=2\delta_i+3i/N+3/(2N)\), where \(\delta_i\) bounds deletion as a fraction of the open set. For a common raw jump bound \(J_i\) the logarithmic variation budget in \nolinkurl{Auxiliary.LogControl} only needs to cover \(J_i l_i\). In Lean \nolinkurl{Auxiliary.LogControl.restart_loss} and \nolinkurl{Auxiliary.Refinement.estimate} prove these two parts of the restart estimate. The induction \nolinkurl{Auxiliary.Chain.bound} allows any finite number of stages and deterministic upper rounding of the price at each stage. In \nolinkurl{bennett_of_restarts} the hypothesis on the limiting tracking failure is replaced by such a chain with price tending to zero. The finite auxiliary bound is given in \isec{one-choice-of-integer-thresholds-and-a-uniform-bound}. Checking the numerical hypotheses uniformly in the stage still requires separate estimates.

\subsection{From integer guards to numerical degree bounds}\label{from-integer-guards-to-numerical-degree-bounds}

For \(N\ge2\) the empty initial state has \(H_0\le60/N\) by \nolinkurl{Auxiliary.Initial.empty}. Indeed \(Q_0\) has size \(N-1\) and the crossing counts vanish. In a row with root \(v\), for fixed first coordinate \(x\), the possible second coordinates are \(v-x,x+v,x-v\). Use only the appropriate candidates for each row and identify the last two when \(v=-v\). Exclude \(x\in\{0,v,-v,2v\}\) and \(2x\in\{0,v,2v\}\). This removes at most ten inputs. Outside them the weighted number of choices is exactly three in each row, and it never exceeds three. The weighted number of ordered pairs is between \(3(N-10)\) and \(3N\). Substitution in the normalized second coordinate gives the stated bound. For the logarithm use \(\log(N/(N-1))\le1/(N-1)\).

At time \(j\) let \(q_\pm=N\exp(-3\tau_j\pm a)\) with \(H_j\le a\) and nonempty open set. Define \[
 D_\pm=3j q_\pm/N\ \pm a q_+/\sqrt N,\qquad
 T_\pm=3 q_\pm^2/(2N)\ \pm a q_+^2/N.
\] Here the two occurrences of each sign agree. The exact normalized errors give \[
 q_-\le q\le q_+,\quad D_-\le D_{2,x}\le D_+,\quad
 T_-\le D_{3,x}\le T_+ \qquad(x\in A).
\] For \textbf{any} open root, its closed neighborhood has size at most \(4+D_{2,x}\), accounting for itself and the doubling neighbors. Thus a valid deletion fraction is \[
 \delta_j=(3j/\sqrt N+1)/\sqrt N+4/q_-
\] provided \(a\le1\). When \(q_->54m_Y+2\), the ordinary set is nonempty by the auxiliary bounds. The Lean statements are \nolinkurl{Witness.neighbors_bound}, \nolinkurl{Witness.local_bounds} and \nolinkurl{Witness.limits}. The first uses a map from crossing pairs to their open endpoints.

Let \(v_0=V+7(B_0+2)+3\) for the uniform overlap bound \(V\) of \isec{one-choice-of-integer-thresholds-and-a-uniform-bound}. The normalized simple degrees at scale \(d>0\) are between \((D_--v_0)/d\) and \(D_+/d\). For the full row operator one can take \(D_+\) for the raw bound and \(2T_+\) for the pair bound. The theorem \nolinkurl{Witness.RestartScale.build} instantiates the improved ordinary estimate using numerical moment and growth bounds and the one-step budgets. The trace excess may use \(1-p_*\) in place of the actual surviving mass \(\pi_i\) when \(\ell(P,t)\le p_*\) and \(i\le t\). This follows from monotonicity and the nonnegative coefficient of the subtracted principal term. In particular the price for the next stage need not refer to any unknown probability of the previous stages.

\clearpage
\section{Discrete priorities and repeated labels}\label{app:finite-continuation}
The estimates in this appendix give a second derivation of the continuation bound. We pass to discrete clocks, prove stability of the resulting finite recursion and sum the costs of testing. In the last five subsections we replace pairs of search paths by closed walks. Their first and last constraints meet in a way that saves a free choice in the enumeration. This argument works even when a Schur triple contains two previously visited labels.

\subsection{Explicit comparison thresholds}\label{explicit-comparison-thresholds}

Here are sufficient bounds with fixed constants, to make the remaining probabilistic work precise. Put \(s_n=\sqrt{n\log n}\). At the cutoff \(j\) the preceding proof gives \(j\ge s_n/2\), \(d=3jp>0\), \(q\le4np\) on good prefixes and \(\log(1+d)\le2r\) for all large \(n\). The first inequality follows from the cutoff limit. The last follows from \(\log d=r+O(\log L)\).

Push the two root decisions and the abort indicator forward to the eight possible Boolean triples. For a root without a reference tree use a zero reference decision and always abort. Write \(A_s(x)\) for reference acceptance probability and \(F_s(x)\) for abort probability, including the depth cutoff. The real marginal is \(P_s(x)\), and the decisions agree off the abort event. The following two inequalities suffice.
\[
 \sup_{s\text{ good},\ x\in Q(s)} A_s(x)\le \frac{2\log(1+d)}{d},\qquad
 E\left[\mathbf1_{\mathcal G}\frac1q\sum_{x\in Q}F_{S_j}(x)\right]\le \frac1{4d}.
 \tag{8}\label{eq8}
\]

The first follows from \hyperlink{lemma4}{Lemma~4} after integrating the derivative and dividing by \(d\). The second follows from \hyperlink{lemma5}{Lemma~5} and \eqref{eq5} because \(d(N^{-1/6+o(1)}+d^{-30})\to0\). In finite terms, once the first-collision contribution is at most \(1/(8d)\), \(d\ge8\) and \(K\) meets the displayed depth threshold, \nolinkurl{bad_rate_budget} gives the second inequality in \eqref{eq8}. Only the second estimate is averaged over good prefixes and roots. In particular no claim is made that every prefix has small failure probability. We get
\[
 E[\mathbf1_{\mathcal G} T]
 \le 4np\cdot\frac{2\log(1+d)}{d} + 4np\cdot\frac{1}{4d}
 \le 12\frac{r}{\log n}s_n+\sqrt n.
\]

The last step uses \(s_n^2=n\log n\) and \(\log n\ge1\). Lean verifies this budget and its limiting consequence in \nolinkurl{coupled_root_bound}, \nolinkurl{ideal_mass_budget}, \nolinkurl{loss_mass_budget}, \nolinkurl{bad_rate_total} and \nolinkurl{bennett_of_bad_read_rate}. The finite object \nolinkurl{RootCoupling} records a probability mass on Boolean outcomes, its real marginal and agreement on successful comparisons. The generic finite construction from a fresh decision tree is verified. The stronger theorem \nolinkurl{bennett_of_checked_searches} takes a finite decision tree on occurrence slots for each good prefix and root. Its successful leaves need only the local certificates above on real ranks. The theorem \nolinkurl{CheckedSearch.coupling} supplies both marginals and agreement. The implementation \nolinkurl{raceProgram} constructs this tree directly. The two copies of the group in its common ranking pool suffice because the program aborts before reusing a vertex. Slots belonging to mutually exclusive branches may share a name. Each realized transcript has distinct names, so its successive ranks have exactly the law of independent continuous priorities observed through comparisons. Equivalently use \nolinkurl{ClockRead.symmetric_read} on the larger pool with distinct occurrence names and map names to their real labels up to the first repetition. The mask \nolinkurl{SafeRows} checks sign orbits and all incident doubling constraints. A row which will certainly reread a name can be stopped immediately: \nolinkurl{safeMask} checks for duplicates among the slots of the two combined lists and for intersections with the target or parent. All these slots would otherwise be read before processing any event, so this only advances the detection of the same failure. In \nolinkurl{bennett_of_races}, the only terminal estimates required are \eqref{eq8} for the explicit finite payoffs \nolinkurl{raceMass} and \nolinkurl{raceLoss}.

\subsection{Independent discrete clocks}\label{independent-discrete-clocks}

A second formulation permits fresh independent draws directly, with no ordering constraints in the expectation. Use \(M\) equally likely values for each new clock, and keep the same stopping rules. The stopped tree reads at most \(N\) distinct names per path. The law of its output is the law obtained by drawing one independent table on \(N\) slots in advance, by deferred decisions. The probability that this table contains a tie is at most \(N^2/M\) by a union bound. Given no ties it is exchangeable and gives the correct priority law. In particular \(M\ge4N^2\) costs at most a factor \(4/3\) on any nonnegative stopped payoff when passing from independent clocks to the conditional ranking law. This comparison and its application to the adaptive search are formalized in \nolinkurl{tied_rate}, \nolinkurl{rankGrid_draw} and \nolinkurl{grid_coupling}.

For fixed child ranks, if the probabilities of a candidate returning true and false are bounded by \(u\) and \(1-u\) respectively, a list of candidates returns acceptance with probability at most \(\prod(1-u)\) and rejection with probability at most \(1-\prod(1-u)\). The proof recursively splits on the first test, assigning no mass to aborts on either side. This is \nolinkurl{agenda_bracket}. The factorization of expected products across disjoint batches of fresh clocks is \nolinkurl{batch_product}.

Thus \nolinkurl{bennett_of_iid_grid} accepts the two estimates \eqref{eq8} with right sides \(3\log(1+d)/(2d)\) and \(3/(16d)\) for these independent draws. The proof above has the necessary slack. For example take \(M\ge N^3\). Couple each grid value to a continuous priority by dividing the priority interval into \(M\) equal subintervals. Outside a tie in the preassigned table the rule reads the same labels and makes the same comparisons. Therefore the error is at most \(N^{-1}\) for either payoff. This is \(o(1/d)\), and the continuous bounds used above are \((1+o(1))\log(1+d)/d\) for success and \(o(1/d)\) for the averaged abort probability. Only ordinal comparisons are used. No absolute clock value affects a stopping decision.

\subsection{The finite recurrence on the residual host}\label{the-finite-recurrence-on-the-residual-host}

There is a further simplification of the success estimate. For each occurrence with label \(x\) and parent constraint \(H\) use the row \(E(x)\) of the simple mixed host in Section~\ref{independent-occurrences-on-the-residual-hypergraph}. Write \(H=\varnothing\) at a root. For \(0\le u<M\) let
\[
 q_{H,x}(u)=\prod_{h\in E(x),\ h\ne H}
 \left(1-\prod_{y\in h\setminus\{x\}}\frac{1}{M}\sum_{v<u}q_{h,y}(v)\right).
\]

The dependence on strictly earlier ranks determines these numbers uniquely. They are in \([0,1]\) by induction. In Lean, \nolinkurl{tree_equation} gives this identity for any host, and \nolinkurl{ideal_rows} proves that the actual tested rows equal these rows whenever the safety check passes. In particular a graph conflict witnessed by \(S\) is retained in the ideal host even if it also comes from doubling. The stopped search aborts at rows with doubling.

At a call with one or two targets and fixed target ranks, the probability of success is at most the product of their \(q\) values, and the probability of a definite negative answer is at most one minus this product. First allow fresh independent clocks even for names repeated across calls. The assertion holds on hitting the depth bound or failing the mask, since both probabilities are zero. Otherwise the loaded slots are disjoint, so the two-sided agenda estimate and batch factorization apply by induction. Each omitted parent contains a later clock and cannot block its children. Inactive candidates have factor one. The tested order can depend on all the loaded ranks since the product bound holds before those ranks are averaged. Finally stopping at the first repeated read can only decrease success. These steps are \nolinkurl{adaptive_bracket}, \nolinkurl{independent_success} and \nolinkurl{grid_success_le}. The theorem \nolinkurl{bennett_of_tree_messages} thus uses the mean of \(q_{\varnothing,x}\) in place of the success mass, with mean set to zero on roots failing the cleanliness test.

For transfer of the continuous estimate to this last recurrence, a tie estimate for just \(N\) labels would be insufficient. For each fixed \(N\) first truncate the occurrence tree at depth \(h\). With branching bounded by \(B=4N^2\), the probability that an arrival decision depends on deeper clocks is at most \(B^h/(h+1)!\) for a random root, by strict descent. This works for both continuous and discretized clocks, since strict descent after rounding implies strict descent before rounding. For fixed \(h\) the number \(D\) of occurrences through depth \(h\) is bounded by \(1+B+\cdots+B^h\). The probability of a tie among their rounded clocks is at most \(D^2/M\). Choose \(h\) and then \(M\ge N^3\) so that the sum of these errors is at most \(1/N\). The choices are uniform over all hosts of this size. This allows the same slack for the independent recurrence as for the stopped procedure.

\subsection{A discrete stability criterion}\label{a-discrete-stability-criterion}

One can work on the grid without approximation of the scalar ODE. Put \(h=d/M\), \(P(z)=\exp(-z-\rho z^2)\), \(z_0=0\) and \(z_{i+1}=z_i+hP(z_i)\). Define
\[
 x_i(v)=h\sum_{u<i}q_{\varnothing,v}(u)-z_i,
 \quad \mu_i=\operatorname{mean}_A x_i,
 \quad U(x)=|\operatorname{mean}_A x|+\|x-\operatorname{mean}_A x\|_s.
\]

On a nonempty \(A\), this energy controls each coordinate with cost \(C=|A|^{1/s}\). Lean uses \nolinkurl{Oscillation} to record the triangle inequality, constant shifts and this control. Assume \(h\,2\exp(2)\le1\), \(\rho(2z_M+1)\le1\). For nonnegative \(\lambda,\epsilon\), the two quantitative requirements are
\[
 (C+1)\epsilon\exp(\lambda z_M)\le1,
 \qquad
 U\left(\frac{q_{\varnothing,\cdot}(i)}{P(z_i)}
    -\exp[-\mu_i(1+2\rho z_i+\rho\mu_i)]\right)
 \le \lambda(U(x_i)+\epsilon).
 \tag{9}\label{eq9}
\]

The second estimate is only needed when the coordinates and the mean of \(x_i\) have absolute value at most one. It is the local estimate to be obtained from the row and spectral bounds in Section~\ref{independent-occurrences-on-the-residual-hypergraph}.

Indeed a step of size \(t=hP(z_i)\) changes the mean by the restoring term \(t(\exp(-a\mu_i)-1)\) plus a perturbation, with \(0\le a=1+2\rho z_i+\rho\mu_i\le2\). The restoring term has opposite sign to the mean and magnitude at most \(2t\exp(2)|\mu_i|\), so cannot overshoot zero. The triangle inequality gives
\[
 U(x_{i+1})+\epsilon
 \le (1+\lambda t)(U(x_i)+\epsilon)
 \le \epsilon\exp(\lambda z_{i+1}).
\]

The first inequality of \eqref{eq9} keeps all coordinates and the mean in range, closing induction. Also \(\exp(z_i)\le 1+2hi\) since \(\exp(t)\le1+2t\) for \(0\le t\le1/2\). Hence \(z_M+1\le\log(1+d)+2\le 3\log(1+d)/2\) for \(\log(1+d)\ge4\). Theorems \nolinkurl{scalar_contract}, \nolinkurl{GridBudget.propagate}, \nolinkurl{GridBudget.endpoint} and \nolinkurl{bennett_of_local_grid} implement these steps, including the reduction to the original stopping-size question. The next estimates reduce the local inequality \eqref{eq9} to static arithmetic conditions.

\textbf{Deleting a parent and taking logarithms.} Write \(c_{H,y}(i)=M^{-1}\sum_{v<i}q_{H,y}(v)\) and \(c_y=c_{\varnothing,y}\). Assume \(0\le b\le1/4\) and \(c_y(i)\le b\) throughout \(A\). For every \(H,y\) with \(y\in A\),
\[
 (1-2b)c_{H,y}(i)\le c_y(i)\le c_{H,y}(i)\le 2b,
 \qquad 0\le c_{H,y}(i)-c_y(i)\le 4b^2.
\]

In fact deletion omits at most one factor, by simplicity of the row. The cumulative sums are nondecreasing. Inducting from rank zero, the upper bound \(2b\) at each previous rank ensures every factor there is at least \(1-2b\). Multiplying the remaining factors and summing establishes the first two inequalities at the next rank, which imply the others. This proof uses only the bound on the full messages at the current rank.

For a graph edge, replacing its deleted child average by the full average costs at most \(4b^2\). For a triple the product difference costs at most \(12b^3\). Writing \(Y\) for the product of deleted averages, the estimate \(|\log(1-Y)+Y|\le2Y^2\) then gives, for \(D_2(v)\) graph and \(D_3(v)\) triple constraints at \(v\) in the ideal host,
\[
 \left|\log q_{\varnothing,v}(i)+
 \sum_{h\in E(v)}\prod_{y\in h\setminus\{v\}}c_y(i)\right|
 \le 12 b^2 D_2(v)+20 b^3 D_3(v).
 \tag{10}\label{eq10}
\]

Lean proves these estimates for the actual finite host in \nolinkurl{ideal_injective}, \nolinkurl{parent_integral}, \nolinkurl{parent_error} and \nolinkurl{row_remainder}. In \eqref{eq9} one can take \(b=(z_M+1)/d\).

\subsection{Static conditions implying the local estimate}\label{static-conditions-implying-the-local-estimate}

The theorem \nolinkurl{bennett_of_static_host} removes the remaining assumption about the behavior of the message recursion from the success estimate. Here are the static conditions of \nolinkurl{HostBounds}. Choose \(Z\ge z_M\), \(b=(Z+1)/d\le1/4\) and \(\rho(2Z+1)\le1\). For \(0\le z\le Z\) and \(|\mu|\le1\), require
\[
 12b^2D_2(v)+20b^3D_3(v)\le a,\quad
 \left|\frac{D_2(v)}d(z+\mu)+\frac{D_3(v)}{d^2}(z+\mu)^2-
 (z+\mu)-\rho(z+\mu)^2\right|\le a.
\]

For any \(x\) in the unit box with mean \(\mu\), define two vectors
\[
 G_v=\frac1d\sum_{\{v,y\}}(x_y-\mu),
 \qquad T_v=\frac{Z+1}{d^2}\sum_{\{v,y,w\}}
   (|x_y-\mu|+|x_w-\mu|).
\]

Require \(U(G)+U(T)\le\kappa U(x)\) and \(|G_v|+T_v+2a\le R\) on \(A\). We use the majorization property that \(|f|\le e^{2+R}(|g|+t+2a)\) implies \(U(f)\le3e^{2+R}(U(g)+U(t)+2a)\). This follows from \(\|f\|_s\le U(f)\le3\|f\|_s\) and the triangle inequality for normalized norms.

To check the implication, substitute \(c_y=(z+x_y)/d\) into \eqref{eq10}. The graph part differs from its constant profile by exactly \(G\). The triple part differs from its constant profile by at most \(T\), by changing one endpoint at a time. Hence the exponent in \(q/P\) differs from \(-\mu(1+2\rho z+\rho\mu)\) by at most \(|G|+T+2a\). The latter scalar exponent has magnitude at most two. Exponentiating costs at most \(e^{2+R}\) in the error. The majorization property proves the local inequality \eqref{eq9} with \(\lambda=3e^{2+R}\kappa\) whenever \(2a\le\kappa\epsilon\). This is formalized in \nolinkurl{profile_sum}, \nolinkurl{scalar_exp_compare} and \nolinkurl{HostBounds.nonlinear}.

For scale, one can take \(Z=1+\log(1+d)\), \(R\) constant, \(a\) of order \(L^{O(1)}(e^{-c_1r}+1/d)\), and \(\kappa\) a sufficiently large constant times \(L^{-3}+\rho(Z+1)\). Indeed the centered graph estimate and the bounded absolute triple incidence operator give these two contributions respectively. With \(\epsilon=2a/\kappa\) the first inequality of \eqref{eq9} follows as in Section~\ref{independent-occurrences-on-the-residual-hypergraph}. The remaining arithmetic input is made explicit below.

\textbf{Reduction to two degrees and the centered graph norm.} Take caps \(D_2(v)\le E\), \(2D_3(v)\le D\) and absolute errors at most \(\eta\) in \(D_2(v)/d\) and \(D_3(v)/d^2\) relative to their targets \(1\) and \(\rho\). Write \(\gamma\) for an upper bound on the normalized \(\ell^s\) norm of the graph adjacency divided by \(d\) acting on mean-zero inputs. The matrix \(W_{vy}\) counting triples containing \(v\) and \(y\) as distinct vertices is symmetric and has row sums \(2D_3(v)\). In Lean, \nolinkurl{triple_image} identifies each such occurrence with its third label and \nolinkurl{incidence_sum} proves the row sum identity. Jensen's inequality in each row followed by the column sum bound gives \(\|W|f|\|_s\le D\|f\|_s\), proved as \nolinkurl{lp_schur}. Thus it suffices to take
\[
 \begin{aligned}
 a &\ge \max\{12Eb^2+10Db^3,\ \eta(Z+1)+\eta(Z+1)^2\},\\
 \kappa &=3\gamma+3(Z+1)D/d^2,\\
 R &=2E/d+2(Z+1)D/d^2+2a.
 \end{aligned}
\]

The normalized norm, its centered energy, and the majorization step are constructed in \nolinkurl{lpOscillation} and \nolinkurl{lpMajorize}. The structure \nolinkurl{SpectralHost} records the two degree estimates, the graph estimate and scalar constraints. Its map \nolinkurl{SpectralHost.bounds} proves all the static conditions above. The final implication \nolinkurl{bennett_of_spectral_host} uses these conditions on the controlled prefixes together with their failure probability and the averaged abort estimate. In particular the success side needs no assumption on the behavior of the message recursion or any estimate on an unfolded tree.

\subsection{A finite accounting of failed reads}\label{a-finite-accounting-of-failed-reads}

For each search call, keep a vector \(V_y\) bounding the expected number of fresh draws with name \(y\) in the search before pruning, together with three nonnegative charges \(B,K,J\). The first two count failures of the local checks and stops at exhausted depth. We use \emph{mask} for the combined test of a safe row and distinct fresh labels within the current lists. The last counts pairs of reads with equal names. All charges use independent draws for occurrences. The leaf at the depth limit sets \(K=1\), and the leaf at a failed mask sets \(B=1\). Other entries at leaves vanish.

For a query of \(x\), average all entries over its possible clock values, then add the averaged \(V_x\) to \(J\) and increment \(V_x\) by one. For two consecutive parts of an agenda with the first part a candidate of ideal success probability \(q\), write \(t=1-q\). Conditional on the loaded ranks use
\[
 V=V_1+tV_2,\quad B=B_1+tB_2,\quad K=K_1+tK_2,
 \qquad J=J_1+tJ_2+\sum_y V_{1,y}V_{2,y}.
\]

The actual probability of reaching the second part is bounded by \(t\) by the two-sided estimate. For pairs with one read in each part, remove this reaching condition and use independent descendant draws. The cross product thus has no factor \(t\).

The probability of abort after pruning is at most \(B+K+J\). To see this, first add to the unpruned abort probability the expected number of equal-name pairs and, for a previously read set \(U\), the sum of expected visit counts over \(U\). Induction at an ask node gives the desired domination since asking a name in \(U\) already incurs a unit charge. This is \nolinkurl{ClockRead.prune_charge}. Theorems \nolinkurl{ClockRead.charge_continue}, \nolinkurl{ReadBill.tests_covers}, and \nolinkurl{ReadBill.grid_bound} prove the recursions and domination on the actual stopped procedure. The implication \nolinkurl{bennett_of_read_counts} accepts as inputs the three separate bounds \(1/(16d)\) on these charges, averaged over a uniform root with the guard indicator. The theorem \nolinkurl{bennett_of_spectral_host} also allows bounding just the actual abort rate, as in the first-collision argument of Section~\ref{repeated-labels-and-exceptional-orbits}.

Care is needed if one uses the three separate bounds. A count of all matching pairs need not equal a first-collision probability. In expanding the charges into the one- and two-path sums of Section~\ref{testing-a-pair-by-a-race}, keep the first repetition within the retained certificate, ordering its candidates with parents before children and retaining both slots of every triple. Trim that initial segment to the union of the two paths witnessing this repetition, including all siblings on them. If it happens before a designated terminal mask, discard the mask test, which costs at most one per call. All further retained candidates come from initialized safe lists. There are at most \(O(d)\) choices of a graph candidate and \(O(d^2)\) choices of a triple in each such list. Thus for any fixed prefix and fixed retained shape each extra edge or triple cancels its corresponding \(d^{-1}\) or \(d^{-2}\) in \eqref{eq6} at cost \(O(1)\), even if its names have appeared before. The resulting \(\exp(O(K\log(K+2)))\) factor is admissible in Section~\ref{repeated-labels-and-exceptional-orbits}. In this count the cross term in the recurrence removes one reaching condition at a split. The finite proof below uses a different count. It bounds the summed weight of all pairs by closed walks, then counts the shortest parts of such walks that contain a repetition.

\subsection{Averaging along a tested path}\label{averaging-along-a-tested-path}

For an agenda with child probabilities \(q_e\) and nonnegative costs \(f_e\), the propagated cost is the sum over \(e\) of \(f_e\) times the product of \(1-q_a\) over earlier list entries. This applies to the depth and mask charges, and to the visits coming from child calls. Dropping all tied predecessors gives an upper bound. If \(e\) activates at rank \(i\), the remaining product uses the target clocks truncated at \(i\). The threshold is strict, including when \(i=0\).

Write \(m\) for the number of grid clocks here. Assume \(f_e\) is a function only of the ranks of the children of \(e\). For each row \(e\) and each rank \(i\), average \(f_e\) on those slots with the indicator that the event is active and activates at \(i\). Multiply by
\[
 \prod_{a\ne e}\operatorname{gate}_a(\min(i,u_{v(a)})),
\]
over all rows excluding the parent, where \(v(a)\) is the owning target and the gate is one factor of the finite recurrence. Sum over \(e,i\). This bounds the propagated cost because the slots of distinct candidates are disjoint on passing the mask. In Lean \nolinkurl{cascade_bound} drops ties, \nolinkurl{earlier_factor} identifies the clamped products and \nolinkurl{batch_marked} factors the independent averages. The resulting operator is \nolinkurl{raceKernel}. Its application to the actual depth charge is \nolinkurl{ReadBill.depth_step}. When every gate is at least \(1/2\), \nolinkurl{raceKernel_drop} bounds the displayed product by twice the product of the full parent-deleted target messages at their clamped ranks. Thus a two-target call retains the second survival factor.

\textbf{A direct discrete depth estimate.} Here is a way to sum the paths without taking a continuous limit. Write \(h=d/m\), \(w_i=1+hi\). Suppose all relevant parent-deleted messages are at most \(C/w_i\) for a fixed \(C\ge1\). Let \(U\) be the larger rank of a call, \(L\) the smaller, with \(L=0\) for a single target. For an integer \(A\ge2\), use \[
 F_k(U,L)=2^{-k}w_U^A/w_L.
\] It dominates a unit charge at depth zero. For an active next candidate at \(i<U\) the product after omission is at most \(2C^2/(w_i w_{\min(i,L)})\). This follows because its owner has rank above \(i\). Also \(w_L/w_{\min(i,L)}\le w_U/w_i\). For a graph candidate the next cost is at most \(2^{-k}w_i^A\). For a triple the other clock \(j\le i\) contributes a factor \(1/w_j\), with two choices for the latest slot. Accounting for both targets gives at most \(2E\) graph and \(D\) triple candidates. Hence the next total is at most \[
 2^{-k}\frac{w_U}{w_L}\,4C^2
 \left(\frac E d+\frac D{d^2}(h+\log(1+d))\right)
 h\sum_{i<U}w_i^{A-2}.
\] Indeed \(h\sum_{j\le i}w_j^{-1}\le h+\log w_i\). By the binomial inequality, \((A-1)h\sum_{i<U}w_i^{A-2}\le w_U^{A-1}-1\). Choosing \(A-1\) at least twice the coefficient of this sum closes the induction. A fixed \(A\) suffices under the stated degrees since \(\rho\log d=o(1)\). The resulting \(2^{-k}(1+d)^A\) is smaller than \((1+d)^{-30}\) for \(k\) a sufficiently large constant times \(\log(1+d)\).

Lean uses the equivalent expression \(2^{-k}w_U^{a+3}/\prod_{y\in T}w_{u_y}\) with \(a=A-2\) for one or two targets. This avoids choosing the latest slot when clocks tie. Theorem \nolinkurl{SpectralHost.path_host} derives the gate lower bound and \(C=2\exp(2+R)\) from the same static estimates used for success. Indeed \(\exp(z_i+\rho z_i^2)\ge1+hi\) follows by induction using \(e^t\ge1+t\), and the log estimate leading to \eqref{eq9} gives \(q_{\varnothing,v}(i)\le e^{2+R}P(z_i)\). A parent deletion then costs at most two.

With \(\beta=(h+\log(1+d))/d\), the marked expectation of the next potential is at most \[
 2^{-k}w_i^{a+2}\frac{j}{m}\beta^{j-1}
\] for an event having \(j\) slots. Sum over the possible latest slot, charging \(1/m\) there and the discrete harmonic sum on each other slot. This is \nolinkurl{event_batch}. The weighted sum and the contraction are verified in \nolinkurl{PathHost.kernel_bound} and \nolinkurl{scalar_kernel}. Consequently \nolinkurl{PathHost.depth_root} bounds the actual finite depth charge, and \nolinkurl{bennett_of_collisions} requires only the two remaining charges when \[
 8C^2(E+D\beta)\le(a+1)d,
 \qquad 2^{-K}(1+d)^{a+2}\le1/(16d).
\]

\subsection{Counting failures without clock variables}\label{static-enumeration-of-all-the-remaining-charges}

The analytic estimates above also remove the clock variables from the remaining two charges. The following formulas give the counting problem before the further reduction \eqref{eq12}. Write \(W=(1+d)^3\). At every call, a candidate \(e\) with \(j\) child slots has weight \[
 \omega_e=\frac{2C^2j}{d}\,\beta^{j-1}.
\] The scalar \(\beta\) and the constant \(C\) are as in the preceding subsection. Set \(P(T,u)=w_U^3/\prod_{y\in T}w_{u_y}\), so \(1\le P(T,u)\le W\) for one or two targets. A child cost bounded by \(P(e,u)f_e\) with nonnegative clock-independent \(f_e\) propagates to a parent cost bounded by \(P(T,u)\sum_e\omega_e f_e\). Indeed the marked estimate for \(a=k=0\) and the clamped survival bound cancel \(w_i^2\). There are at most \(U\) possible activation ranks, with \(U\le mw_U/d\). This is \nolinkurl{PathHost.weighted_cascade}.

Here and below a child indexed by \(e\) uses its set of slots as targets and the complete constraint as parent. Superscripts on the following counts are suppressed. All counts are zero when the remaining depth is zero. On a failed mask with positive remaining depth set \(B=1\) and all other counts to zero. Otherwise let \(S\) be the combined rows and \(X\) their concatenated slot list, which has distinct names. On a passing call set
\[
 \begin{aligned}
 B&=\sum_{e\in S}\omega_e B_e,\\
 V_y&=\mathbf 1_{y\in X}+\sum_{e\in S}\omega_e V_{e,y},\\
 J&=\sum_{e\in S}\omega_e J_e
   +W\sum_{y\in X}\sum_{e\in S} V_{e,y}
   +W^2\sum_{e\in S}\sum_y V_{e,y}
      \sum_{a\in S\setminus\{e\}}V_{a,y}.
 \end{aligned}
\]

The right sides use one less depth. These are the finite recursions \nolinkurl{pathSum} and \nolinkurl{pairSum}. The second term of \(J\) counts equal names between the initialized slots and a descendant. The third term removes the reaching conditions at the split and sums over \textbf{distinct} child calls. A pair inside a common child is propagated only by the first term. In particular one never counts a raw occurrence paired with itself. Multiplying each bound by \(P(T,u)\) dominates the corresponding clock-dependent charge. The factor \(W\) per arm covers any initial ranks after a split. The Lean proofs are \nolinkurl{agenda_collision}, \nolinkurl{load_collision}, \nolinkurl{PathHost.request_bound}, and \nolinkurl{PathHost.collision_bound}.

At root \(x\) set \(H_s(x)=W(B+J+V_x)\), accounting also for the initial read of \(x\). No clock variables remain in \(H_s(x)\), defined as \nolinkurl{graphCharge}. The sufficient inequality for \nolinkurl{bennett_of_weighted_patterns} on this side is precisely
\[
 \mathbb E\left[\mathbf 1_{\mathcal G}
  \frac1{|Q|}\sum_{x\in Q}H_s(x)\right] \le \frac1{16d}.
 \tag{11}\label{eq11}
\]

This suffices for each of the two remaining charges by \nolinkurl{PathHost.graph_charge}. The weights are \(O(1/d)\) for graph candidates and \(O((1+\log(1+d))/d^2)\) for triples. The factors of \(W\) occur at most three times in a term. Thus expanding these nonnegative sums has the same \(d^{-m_{\rm slots}}N^{o(1)}\) cost as \eqref{eq6} for each retained shape, including the bounded number of raw junction slots. The first-repetition trimming argument in the preceding accounting discussion applies to these sums. In the formal proof, \eqref{eq12}--\eqref{eq17} establish \eqref{eq11} through a reduction to closed walks, without needing the direct enumeration of Section~8.

On the final guarded state the numerical hypotheses in \nolinkurl{Witness.EndScale} suffice for the row bounds of the independent recurrence. With \(D_\pm,T_\pm,v_0\) from \isec{from-integer-guards-to-numerical-degree-bounds} they include \[
 \max(d-D_-,D_+-d)+v_0\le d\eta,\qquad
 \max(d^2\rho-T_-,T_+-d^2\rho)+54m_K+18\le d^2\eta .
\] The second bound allows \(54m_K+12\) for opposite pairs and six further exceptional pairs. The theorem \nolinkurl{Witness.terminal_degrees} supplies the corresponding actual simple and triple degree bounds, and \nolinkurl{Witness.EndScale.host} constructs the numerical host used by the comparison. The theorem \nolinkurl{bennett_of_scales} combines this with the finite restart chain, the conditional trace calculation and \eqref{eq11}. Its remaining numerical assumptions are recorded by \nolinkurl{Witness.FinalScale} and the scale and limit hypotheses in the theorem statement.

\subsection{Removing common initial paths}\label{removing-common-initial-paths}

The comparison in \nolinkurl{Transport.reduce} and \nolinkurl{Transport.endpoint} bounds \eqref{eq11} by a sum of local contributions. Write \(A\) for the ordinary set. In the ideal host take all events \(e=(x,B_e)\) at \(x\in A\), with no parent exclusion. Form a matrix on \(A\) by \[
 M_{xy}=\sum_{e\text{ at }x:\ y\in B_e}\omega_e
       =\frac{2C^2}{d}\mathbf1_{\{x,y\}\text{ a graph edge}}
       +\frac{4C^2\beta}{d}\#\{z:\{x,y,z\}\text{ a triple}\}.
\] Both summands are symmetric. The row and column sums are at most \(A_0=2C^2E/d+4C^2\beta D/d\), where \(E\) bounds the graph degree and \(D\) bounds twice the triple degree.

Let \(F_i(T,P)\) be one if the mask fails, and otherwise the two junction terms in the recurrence for \(J\) with depth \(i\) on the arms. For a function \(f\) on calls put \[
 (\mathcal Sf)(x)=\sum_{e\text{ at }x}\omega_e f(B_e,\{x\}\cup B_e)
 \quad\text{and}\quad \mathcal T f=\sum_{x\in A}(\mathcal Sf)(x).
\] At nonordinary vertices the ideal row is empty. If \(L_i=B_i+J_i\), where the subscript denotes remaining depth, then \[
 L_{i+1}(T,P)\le F_i(T,P)+\sum_{y\in T}(\mathcal S L_i)(y).
\] Indeed passing rows are subsets of the ideal rows, and the omitted contributions are nonnegative. Applying \(\mathcal T\) to the last sum uses the column sums of \(M\) and costs at most \(A_0\mathcal T L_i\). Since \(L_0=0\) and \(F_i\) increases with depth, \(\mathcal T L_k\le(1+A_0)^k\mathcal T F_k\). The same argument with the initial root sum gives \[
 \sum_{x\in Q}H_s(x)\le (1+d)^3(1+A_0)^k
 \left(\sum_{x\in Q}F_k(\{x\},\varnothing)+\mathcal T F_k+
       \sum_{x\in Q}V_{k,x}(\{x\},\varnothing)\right).
 \tag{12}\label{eq12}
\] This dispenses with the entire common path preceding a split. The three terms on the right define \nolinkurl{Transport.localCost}. In \nolinkurl{bennett_of_local_charges} their restricted expectation multiplied by \((1+d)^3(2+a_*)^k/q_-\) must be at most \(1/(16d)\), where \(a_*\) is the integer power in the depth estimate, \(A_0\le1+a_*\) and \(q_-\) is the lower open-set bound of \isec{from-integer-guards-to-numerical-degree-bounds}. No terminal spectral condition has been imposed in this expectation. The next calculation eliminates the remaining pairs.

\subsection{Replacing all split terms by closed walks}\label{replacing-all-split-terms-by-closed-walks}

The following reduction, \nolinkurl{Walk.local_bound}, removes the pairs of search histories from \eqref{eq12}. Write \(F\) for a constraint in the ideal host and \(w(F)=\omega_e\) for any orientation of \(F\). All the vertices of \(F\) lie in the ordinary set \(A\). Between distinct \(x,y\in A\) the constraints are the edge \(\{x,y\}\) if present and the triples \(\{x,y,z\}\) for all admissible third labels \(z\in A\). The weighted sum over events at \(x\) and a distinguished slot is exactly the weighted sum over \(y\) and constraints containing both \(x,y\), by \nolinkurl{Walk.through_weight}.

Write \(K_i(x,P;y,Q)\) for the total weight of length-\(i\) walks from \(x\) to \(y\) in this host. Each step uses distinct endpoints in a constraint and contributes its weight. Consecutive constraints must differ. At the two ends the constraints \(P,Q\) are excluded, with the empty set standing for no exclusion. At length zero take \(\mathbf1_{\{x=y,\ P\ne Q\}}\). This convention tests adjacent constraints even when a subwalk has no steps. Reversal preserves weight, and splitting at one distinguished step gives \[
 K_{i+1+j}(x,P;y,Q)=
 \sum_{u,v\in A}\sum_{F\ni u,v,\ u\ne v}
 K_i(x,P;u,F)\, w(F)\, K_j(v,F;y,Q).
\] These identities are \nolinkurl{Walk.flip} and \nolinkurl{Walk.join}. No inequality between the first and last constraints is imposed at the two free ends. Write \(B_l\) for the sum of \(K_i\) over \(1\le i\le l\), and \[
 R_l=\sum_y B_l(y,\varnothing;y,\varnothing).
\]

Assume \(d,C,\log(1+d)\ge1\). Then \(d^2 w(F)\ge1\). For the visits to \(y\) at depth \(k\), \nolinkurl{Walk.path_bound} gives \[
 V_{k,y}(T,P)\le d^2\sum_{x\in T} B_k(x,P;y,\varnothing).
\] The initial unweighted read accounts for the \(d^2\). At a passing call all inspected constraints are ideal, and the parent is excluded. Iterating the one-step bound proves the assertion. In particular the third term in \eqref{eq12} costs at most \(d^2R_k\).

For a candidate \(e=(x,B_e)\), \(F=\{x\}\cup B_e\), put \[
 b_e(y)=w(F)\left(\mathbf1_{\{y\in B_e\}}+
 \sum_{v\in B_e} B_k(v,F;y,\varnothing)\right).
\] Both the raw slot indicator and the arm cost \(W V_{k,y}(B_e,F)\) are at most \(U b_e(y)\) for \(U=(1+d)^3d^4\). In fact for the arm the indicator inside the parentheses may be dropped. Use the original decomposition into distinct child pairs and current slots against child arms. When the slot and the child come from different candidates, the two contributions together cost at most twice the product bound. For the same candidate use the arm bound without the indicator. Thus the latter cost is linear in \(U\), with one actual slot required to equal \(y\). This distinction prevents introducing a spurious walk consisting of an immediate reversal.

Here are the three resulting sums. Put \(l=2k+3\), \(H=(k+1)(k+2)\), and take any \(A_1\ge A_0\), \(A_1\ge0\).

\begin{itemize}
\tightlist
\item
  \textbf{Same target, distinct candidates.} After fixing \(e\) at \(x\) the other candidate must exclude \(F\). Its summed branch bound uses \(B_{k+1}(x,F;y,\varnothing)\). Thus summing the two factors over \(x,e,y\) gives at most \(H R_l\) by reversal and the split identity at \(F\). There are at most \((k+1)^2\) pairs of lengths. See \nolinkurl{Walk.split_limit} and \nolinkurl{Walk.localFork_bound}.
\item
  \textbf{Different targets in the parent.} The two walks start from different slots of the parent and exclude it. Reverse one walk and join at the parent. Changing from the parent orientation to the two distinguished slots has multiplicity at most one, since the two slots determine the remaining vertex of the parent triple. Summing with the parent weight gives at most \(H R_l\), by \nolinkurl{Walk.wedge_bound} and \nolinkurl{Walk.bridge_bound}.
\item
  \textbf{Same candidate.} For equal first and last slots the arm returns to its own start. Dropping the exclusion and using the column bound for incoming weights costs at most \(A_1 R_k\). For different slots join at their triple, which was excluded at the next step. This costs at most \(R_{k+1}\) by the same change of orientation. See \nolinkurl{Walk.relative_bound} and \nolinkurl{Walk.own_bound}.
\end{itemize}

Let \(M(T,P)\) be the indicator of a failed mask. Set \[
 M_*=\sum_{x\in Q}M(\{x\},\varnothing)+\mathcal T M,
 \qquad F_*=(1+A_1)\big(2U^2H+U(A_1+1)\big)+2U^2H+d^2 .
\] The same-target and same-candidate terms occur at the root and under \(\mathcal T\), costing the factor \(1+A_1\) by the column bound. Different targets can occur only under \(\mathcal T\). Therefore \[
 \text{the parenthesized expression in (12)}\le M_*+F_* R_{2k+3}.
 \tag{13}\label{eq13}
\] In \nolinkurl{bennett_of_walks} take \(A_1=1+a_*\). The restricted expectation of the right side of \eqref{eq13}, multiplied by the same coefficient \((1+d)^3(2+a_*)^k/q_-\) as in \eqref{eq12}, must be at most \(1/(16d)\). Equation \eqref{eq13} is deterministic and includes walks with more than one repeated vertex. To use it asymptotically one must still bound those walks and the failed masks.

\subsection{Short returns and exceptional rows}\label{reduction-of-the-mask-to-short-returns-and-a-protected-set-error}

Write \(P=S\cup Q\) for the labels still present. Here \(S\) denotes the selected set. Charge each \(x\in Q\) failing the one-vertex condition \nolinkurl{SafeRows} to one of four events.

\begin{itemize}
\tightlist
\item
  \(x=-x\), contributing at most two roots in total.
\item
  \(x\ne-x\) and both \(x,-x\) lie in \(P\).
\item
  \(x\ne-x\) and \(P\) contains \(x\) and a label \(y\notin\{x,-x\}\) satisfying \(y=-y\), \(y=2x\) or \(2y=\pm x\). There are at most seven choices of \(y\).
\item
  \(P\) contains \(\{x,y,-y,z\}\), with \(x,y,z\) in distinct two-element sign orbits and \(z\in\{x+y,x-y,y-x\}\).
\end{itemize}

Indeed consider any distinct Schur triple incident to a clean root, with its two other vertices in \(P\). A fixed vertex or a doubling relation at the root gives the third event. If the other vertices are opposites, one has \(x=0\) or \(x=\pm 2y\). Otherwise an unclean vertex in the triple supplies a sign pair in \(P\), giving the fourth event. These checks also cover selected witnesses on graph rows. See \nolinkurl{Walk.Local.safe} and \nolinkurl{Walk.Local.row_charge}.

Use \eqref{eq1a} with protected size 8, at time \(j\). Set \(t=j^2/(2N)\), \(\nu=-\log N+a+24j/N\), \(\varepsilon=j\cdot\mathrm{orbitError}(N,j,8,B,a,V)\). Here \(\mathrm{orbitError}(N,j,k,B,a,V)\) is \(E\) from \isec{one-choice-of-integer-thresholds-and-a-uniform-bound} with horizon \(j\), representation bound \(B\), label capacity \(k\) and overlap bound \(V\). For this application and for \eqref{eq16} we use the union estimate directly with the indicated capacity, independently of the order used to bound failure of the auxiliary counts. Write \(\mathrm{missing}(U)=(-U)\setminus U\). Assume \(j\exp(\nu+3t)\le1\). For \(|U|\le4\) sum the protected estimate over partitions \(U=X\sqcup Y\) into selected and open labels. Each summand is at most \[
 \exp(\varepsilon-c(U)t)\big(j\exp(\nu+3t)\big)^{|X|}
       \big(1+j\exp(\nu+2t)\big)^{|\mathrm{missing}(U)|},
\] where \(c(U)\) is the initial orbit coefficient. The final factor and the number of partitions are each at most \(16\). The respective coefficients for the last three events are \(4\), at least \(5\), and \(10\). Thus the restricted expected count of failing roots is at most \[
 L=2+256e^\varepsilon\left(Ne^{-4t}+7Ne^{-5t}+3N^2e^{-10t}\right).
\] The proof is in \nolinkurl{Walk.Local.coverage}, \nolinkurl{Walk.Local.Small.row_estimate} and \nolinkurl{Walk.anomaly}.

Assume \(d,C,\log(1+d)\ge1\). Every allowed step through an ideal edge or triple has weight at least \(d^{-2}\). At a root or child with all target rows safe, any slot intersecting its parent or target yields a return of length two through a constraint different from the parent. Two distinct candidates sharing a slot give a return of length two if their targets agree. For different targets the common parent closes a return of length three. The two candidates in this last construction must use different constraints, since an identical constraint would already give a slot intersecting the target. Hence each failure of the remaining mask tests costs at most \(d^6\) times the sum of short return weights at the targets. Counting root occurrences directly and child occurrences by the column bound gives \nolinkurl{Walk.mask_bound}. Since \(R_3\le R_{2k+3}\) we obtain \[
 \mathbb E[1_{\mathcal G}(M_*+F_*R_{2k+3})]\le
 (1+A_1)L+\big((1+A_1)d^6+F_*\big)
       \mathbb E[1_{\mathcal G}R_{2k+3}].
 \tag{14}\label{eq14}
\] The theorem \nolinkurl{bennett_of_returns} replaces the cost in \nolinkurl{bennett_of_walks} by this right side, with the same multiplier. In the intended regime \(t=(1/6+o(1))\log N\), \(\varepsilon=o(\log N)\) gives \(L=N^{1/3+o(1)}\). The only random quantity in \eqref{eq14} still requiring an estimate is the restricted first moment of the return weight.

\subsection{Reducing returns to minimal repetitions}\label{reducing-returns-to-minimal-repetitions}

Orient a traversal of a full constraint \(F\) from \(x\) to \(y\) by recording \((x,F,y)\). Adjacent traversals agree at the linking vertex and have unequal constraints. A word \(W\) of length \(i>0\) has support \(\Lambda(W)\), the union of its constraints, and size \(s(W)=\sum_{F\text{ in }W}(|F|-1)\) with multiplicities. A word has weight the product of its step weights. By \nolinkurl{Walk.Arc.kernel_eq}, summing weights with prescribed initial and terminal conditions gives exactly \(K_i\).

Call \(W\) bad if an oriented endpoint fails \nolinkurl{SafeRows} or \(|\Lambda(W)|\le s(W)\). Every legal word has \(|\Lambda(W)|\le 1+s(W)\), since each further constraint meets its predecessor. For a closed traversal of length at least two the first constraint meets the remaining support at both its oriented endpoints, proving badness. There are no one-step returns. Write \(B_i\) for the sum of weights of all bad words of length \(i\), with arbitrary endpoints. For \(i\ge2\) write \(J_i\) for the portion with \textbf{both} one-step deletions good, meaning the prefix and suffix of length \(i-1\).

If \(L_0\) counts failing roots in \(Q\), then \[
 B_1\le 2A_1 L_0,\qquad
 B_{i+1}\le 2A_1 B_i+J_{i+1}\quad(i\ge1).
\] For a one-step word the support bound is an equality, so failures arise only at its endpoints. For longer words divide the nonminimal cases according to whether a bad prefix or a bad suffix survives. Extending a fixed word at either end contributes total weight at most \(A_1\) times its weight, by the row bound and reversal. Consequently \[
 R_l\le\sum_{i=1}^l B_i
 \le l(1+2A_1)^l\left(2A_1 L_0+\sum_{i=2}^{l+1}J_i\right).
 \tag{15}\label{eq15}
\] The last sum includes one extra nonnegative term to simplify indexing. See \nolinkurl{Walk.Arc.Bound.recurrence}, \nolinkurl{Walk.Arc.Bound.base} and \nolinkurl{Walk.Arc.Bound.total}.

For a word counted in \(J_i\), write the traversals as \(a,W,b\). Both proper end deletions have support size exactly one more than their size parameter. When \(W\) is nonempty, the constraint of \(a\) meets \(\Lambda(W)\) only at its destination, and the constraint of \(b\) meets \(\Lambda(W)\) only at its source. Since the whole word is bad, the constraint of \(a\) meets the support of \(W,b\) in at least two places. One obtains a common label of the first and last constraints outside \(\Lambda(W)\), distinct from both linking vertices. For \(W\) empty this follows from the same intersection count and the single link. In either case \[
 s(a,W,b)-1\le|\Lambda(a,W,b)|\le s(a,W,b).
\] See \nolinkurl{Walk.Arc.critical.parts}, \nolinkurl{Walk.Arc.critical.share} and \nolinkurl{Walk.Arc.critical.card}. The possible one-label deficit matters in a protected-set estimate. Equation \eqref{eq15} still requires counting these minimal repetitions.

\subsection{Counting repetitions by completing Schur triples}\label{counting-minimal-repetitions-using-completed-schur-triples}

For a word counted in \(J_i\) replace each graph constraint by a three-element Schur triple using one of its selected witnesses. Choose the witness deterministically for the traversal. A three-element open constraint stays unchanged. Let \(U\) be the union of all these completed triples. Every label of \(U\) is clean. For graph constraints this follows from \nolinkurl{link_conflict} and the safe row at the source, which also excludes doubling. For a triple it follows from the candidate test. In particular \(U\) contains no pair \(x,-x\) and no self-opposite element. Removing the selected set from each completed triple recovers its original open constraint. Thus \[
 Y=U\setminus S=\Lambda(W),\qquad |Y|\le s(W),\qquad |U|\le 3i .
\]

The first completed triple \(T\) differs from every subsequent triple. Indeed the common closing label in \nolinkurl{Walk.Arc.critical.share} lies outside the middle support. The last constraint differs from the first for two steps by nonbacktracking. For more steps, equality would identify the two linking vertices of the middle word, contradicting its full support size. These arguments are formalized in \nolinkurl{Walk.Generate.first_ne}. The tail of the completed word is connected by consecutive intersections and its union shares at least two labels with \(T\).

Here is a generation argument valid for any modulus. Allow either a free choice of a new label, or the addition of a new label among \(x+y,x-y,y-x\) from two labels already generated. For sets of size \(q\), consider the two bounds \(2\#\mathrm{free}\le q\) and \(2\#\mathrm{free}\le q+1\). Generating one triple from scratch uses two free choices. Adjoining an intersecting triple preserves either bound. If two labels of the triple are already known, its third element requires no free choice. In particular, an intersection of size exactly two improves the second bound to the first.

To prove the stronger bound on \(U\), split the tail into two connected parts meeting at a vertex. If one part contains at least two labels of \(T\), apply induction to that part together with \(T\), then adjoin the other part. If neither does, their union contains exactly two labels of \(T\). Generate the tail first under the weaker bound and adjoin \(T\) last. A tail consisting of one triple meets \(T\) in exactly two labels, since it differs from \(T\). This proves \[
  2\#\mathrm{free}\le |U|.
\] See \nolinkurl{Walk.Generate.Grouped.cheap} and \nolinkurl{Walk.Generate.compress}. This count includes repeated witnesses and both possible support sizes in \eqref{eq15}.

Fix \(H\ge3(l+1)\) and \(i\le l+1\). The number of possible sets \(U\) of size \(q\le H\) is at most \[
 (1+3H^2)^q N^{\lfloor q/2\rfloor}.
\] Indeed, each step makes a free choice or takes one of at most \(3H^2\) forced labels. This is \nolinkurl{Walk.Generate.catalog_card}. For a fixed set the number of traversals is at most \(q^3\), by specifying both oriented endpoints and the possible extra open label, repeating the destination in this encoding for a graph step. Thus there are at most \((H^3)^i\) open words per set.

Use the protected estimate with size \(2H\) and write \[
 t=\frac{j^2}{2N},\quad \nu_H=-\log N+a+6Hj/N,\quad
 \varepsilon_H=j\cdot\mathrm{orbitError}(N,j,2H,B,a,V).
\] Take \(D_0\ge1\) satisfying \[
 je^{\nu_H+2t}\le1,\qquad
 je^{\nu_H}\le D_0/\sqrt N,\qquad
 e^{-3t}/d\le D_0/\sqrt N .
\] For a fixed \(U\) with distinct sign orbits, let \(X\subset U\), \(Y=U\setminus X\). Its initial orbit coefficient is \(3|U|\). Consequently the restricted expectation of \(d^{-|Y|}1_{\{X\subseteq S,Y\subseteq Q\}}\) is at most \[
 e^{\varepsilon_H}2^{|U|}(je^{\nu_H})^{|X|}(e^{-3t}/d)^{|Y|}
 \le e^{\varepsilon_H}(2D_0/\sqrt N)^{|U|}.
\] Keeping \(d^{-|Y|}\) is essential when the length grows. Each step contributes at most \(P_0d^{-(|F|-1)}\), where \(P_0=4C^2(1+d\beta)\). By \(d\ge1\) and \(|Y|\le s(W)\), the weight of a word is at most \(P_0^i d^{-|Y|}\). Sum over all \(2^{|U|}\) choices of \(X\), and over the sets and words counted above. The powers of \(N\) cancel because \(N^{\lfloor q/2\rfloor}\le(\sqrt N)^q\). This proves, for \(2\le i\le l+1\), \[
 \mathbb E[1_{\mathcal G}J_i]\le
 (1+P_0H^3)^{l+1}(H+1)\big((1+3H^2)4D_0\big)^H e^{\varepsilon_H}
 =:J .
 \tag{16}\label{eq16}
\] The Lean proofs are \nolinkurl{Walk.Generate.seed_sum}, \nolinkurl{Walk.Generate.guard}, \nolinkurl{Walk.Generate.Guard.level} and \nolinkurl{Walk.Generate.Guard.seed}.

Combining \eqref{eq14}--\eqref{eq16} with \(H=3(l+1)\) gives the following explicit sufficient inequality. Write \(A_1=1+a_*\), \(l=2k+3\) and use \(L_{\rm row}\) for \(L\) from \eqref{eq14} to distinguish it from the logarithm of \(N\). \[
 \frac{(1+d)^3(1+A_1)^k}{q_-}
 \left((1+A_1)L_{\rm row}
 +((1+A_1)d^6+F_*)\,l(1+2A_1)^l(2A_1L_{\rm row}+lJ)\right)
 \le\frac1{16d}.
 \tag{17}\label{eq17}
\] See \nolinkurl{Walk.return_estimate}, \nolinkurl{Walk.comparison} and \nolinkurl{bennett_of_numbers}. In the intended parameter regime \(l=O(r)\), \(a_*,C=O(1)\), \(D_0=(\log N)^{O(1)}\), \(d\beta=O(r)\) and \(\varepsilon_H=o(1)\). Hence \(\log J=O(r\log\log N)=o(\log N)\). With \(q_-=N^{1/2+o(1)}\) and \(L_{\rm row}=N^{1/3+o(1)}\) the left side is \(N^{-1/6+o(1)}\). This route does not require the earlier direct enumeration of pairs of reads in \hyperlink{lemma5}{Lemma~5}. It uses the finite reduction to nonbacktracking returns, and includes closures through a previously used triple.

\clearpage
\section{Explicit parameters and the limit}\label{app:finite-trajectory}

\subsection{Numerical conditions for the guarded trajectory}\label{numerical-conditions-for-the-guarded-trajectory}

We now choose deterministic parameters satisfying all the finite estimates. The objects called \nolinkurl{Auxiliary.Witness.Day.Schedule} in the formal proof list scalar inequalities and finite sums. Once these hold, \nolinkurl{bennett_of_schedules} combines the prefix and continuation estimates.

At a single observation time \(i\) use \(q_\pm=\exp(\log N-3\tau_i\pm a)\) for the available size. Use the caps on the five auxiliary counts from \isec{explicit-price-for-a-first-auxiliary-failure} and \isec{one-choice-of-integer-thresholds-and-a-uniform-bound}. In particular let \(Y\) bound the number outside the ordinary set, \(V_0\) the overlap, \(K_0\) the opposite pair count and \(W_0\) each of the three doubled witness counts. Put \[
 D_+=q_+(3i/\sqrt N+1)/\sqrt N,\qquad H_+=5q_+^2/N.
\] All active rows have \(D\le D_+\) and \(H\le H_+\) when \(a\le1\), since each normalizing weight lies in \([1,3]\). Here \(H\) counts ordered pairs. The rejected birth count is at most \(9W_0+8\). Use \(\delta_i\in[(3i/\sqrt N+1)/\sqrt N+4/q_-,1/2]\) for the deletion fraction and require \(Y<q_-\). Substitute these bounds into the nonnegative terms in the local jump, conditional first absolute moment and drift estimates, using \(q_-\) and \(q_--Y\) for available and ordinary denominators. For the variance use the jump bound times the conditional first absolute moment. This includes the logarithmic coordinate. The resulting explicit expressions are \nolinkurl{Day.data} and \nolinkurl{Day.DayData.Check}. Both the four types of active rows and the ordinary copies stopped at departure use these bounds, as proved by \nolinkurl{Day.DayData.Ready.budget} and \nolinkurl{Day.DayData.Ready.ordinaryBudget}.

For each horizon \nolinkurl{Day.Terms} requires \(J_i\le J\) and \(\sum_i v_i\le V\), where \(v_i\) is the variance bound. Denote the drift error bound by \(e_i\). With positive threshold \(b\) let \(A=2b+\sum_i e_i\). The price for imposing the five auxiliary bounds and controlling the martingales up to this horizon is at most \[
 N^{-37}+(16N+2)\exp\!\left(-\frac{b^2}{4V+4bJ}\right).
\] The auxiliary bounds require \nolinkurl{Witness.Scales}. Start with \(60/N\) and check \nolinkurl{extend} from zero using \(A\). At a restart after \(o+j\) choices, prove the refined ordinary bound on \([o,o+j]\) by \nolinkurl{Witness.RestartScale}. Its additional price \nolinkurl{Day.renewal} is the noise bound for the ordinary copies plus the weighted trace errors. Check \nolinkurl{update} on this interval and \nolinkurl{extend} on the new interval. Accumulate both prices at each step. The check that the new and old guards agree where required follows from the ordering of their tolerances. The proof of \nolinkurl{Day.Schedule.build} turns the resulting sequence of inequalities into the required good-prefix estimate. Establishing the checks for a family of parameters tending to the stated limit is a separate step.

\subsection{Explicit rates for a single stage}\label{explicit-rates-for-a-single-stage}

For the finite Lean checks we can use a separate set of tolerances with simpler exponents. In this appendix \(B\) is the representation bound \(B_0\) of Appendix~A. In this paragraph \(\lambda=(\log N)/2\), \(\tau_i=i^2/(2N)\) and \(t=\lambda-3\tau_i\). Let \(n_1\) be the stage horizon, \(r\le\lambda-3\tau_{n_1}\), \(1000\le\mu\le r/5000\), \(R\le5000\mu\), \(0\le a\le1\). Assume \[
 n_1\le e^{\lambda+\mu},\qquad B,h\le e^\mu .
\] These are the hypotheses of \nolinkurl{Day.Rates.Stage}. The following bounds are uniform for \(i\le n_1\). The caps in \nolinkurl{Day.data} satisfy \[
\begin{aligned}
 q_-&\ge e^{\lambda+t-\mu},& q_+&\le e^{\lambda+t+\mu},&
 D_+&\le e^{t+5\mu},& H_+&\le e^{2t+5\mu},\\
 V_0&\le e^{10\mu},& Y&\le e^{\lambda+10\mu},&
 K_0&\le e^{t+10\mu},& 9W_0+8&\le e^{t+10\mu}.
\end{aligned}
\] For the last two bounds the uninflated counting scales are \(i e^{-4\tau_i}\) and \(i e^{-3\tau_i}\). Using \(i\le e^{\lambda+\mu}\) and \(R/1500\le4\mu\) gives room for the factors from rounding and union bounds. In particular \(q_--Y\ge e^{\lambda+t-2\mu}\).

Take \(\delta_i=e^{-\lambda+5\mu}\). The two bounds on raw jumps are at most \(e^{-t+25\mu}\) and their conditional absolute first moments are at most \(e^{-\lambda+18\mu}\). The log jump is at most \(e^{-\lambda+10\mu}\). The three error bounds for the \(D,H,\log\) coordinates are at most \(e^{-\lambda-t+c\mu}\) with \(c=30,32,25\) respectively. These estimates include the normalizing weights and rejected births. See \nolinkurl{Rates.Regime.uCost}, \nolinkurl{zCost} and \nolinkurl{logCost}. Hence use \[
 J_i=J=e^{-r+30\mu},\qquad v_i=e_i=e^{-\lambda-r+50\mu},
 \qquad V=e^{-r+51\mu}.
\] The total of the deterministic errors is also at most \(V\). The uniform substitutions are verified by \nolinkurl{Rates.Stage.profile} and \nolinkurl{Rates.Stage.terms}.

If \(a\le e^{-100\mu}\) and \(k\le e^{10\mu}\), then \(a+3kn_1/N\le e^{-95\mu}\) and the cumulative orbit error for \(k\) protected labels is at most \(e^{-84\mu}\). Thus the checks \nolinkurl{Witness.Scales} follow under \[
 R\ge10^5,\qquad hR\ge10^5\log N,\qquad
 B\ge e^2 n_1(3n_1/\sqrt N+1)/\sqrt N+40\log N.
\] For \(\lambda\le e^\mu\) and \(b=e^{-2r/5}\), the denominator in the martingale exponent is at most \(e^{-r+55\mu}\) and \(b^2/(4V+4bJ)\ge100\lambda\). The combined price of the five auxiliary counts and the martingales is at most \(e^{-70\lambda}\). These inequalities are \nolinkurl{Rates.Stage.scales} and \nolinkurl{Rates.Stage.price}.

To initialize, assume \(r\ge999\lambda/1000\) and \(n_1/\sqrt N\le\mu\). Then the amplification sum is at most \(6\tau_{n_1}+14 n_1/\sqrt N\le r/50\). The tolerance \(I=e^{-\lambda/5}\) suffices in \nolinkurl{Rates.Stage.initial}. For a renewal at \(n_0=o+j\le n_1\), require the refined ordinary error and \(I\) both at most \(e^{-r/10}\) and \[
 6(\tau_{n_1}-\tau_{n_0})+14(n_1-n_0)/\sqrt N\le r/50 .
\] The auxiliary update at \(n_0\) has error at most \(e^{-r/10+14\mu}\). Ordinary Gronwall on the extension then gives the new tolerance \(a=e^{-r/30}\), provided the previous tolerance does not exceed it. See \nolinkurl{Rates.Stage.restart} and \nolinkurl{Rates.Stage.renew}. The next subsection supplies the refined estimate and iterates these checks.

\subsection{Iterating the numerical renewal}\label{iterating-the-numerical-renewal}

The single-stage checks suffice for the following finite trajectory statement. Write \(\lambda=(\log N)/2\), \(\sigma=\log\lambda\), \(r_i=\lambda-3\tau_i\) and \(\mu_i=r_i/5000\). Choose \(R\le\lambda\) with \(\mu_0^*=R/5000\) satisfying \[
 \sigma\ge100,\qquad \mu_0^*\ge10^6,\qquad \mu_0^*\ge10^6\sigma,
 \qquad (\mu_0^*)^3\ge10^{10}\sigma\lambda^2.
 \tag{18}\label{eq18}
\] Use \(B=h=\lceil10^6\lambda\rceil\), \(o=\lceil\sqrt N\rceil\), \(I=e^{-\lambda/5}\). At horizon \(n_1\) with \(r=r_{n_1}\ge R\) set \(\mu=\mu_{n_1}\) and take \(a=I\) if \(r\ge999\lambda/1000\), \(a=e^{-r/30}\) otherwise. In the guard impose the five caps and tolerance \(a\) at every time, and also tolerance \(I\) through \(o\). Then \[
 1-\mathbb E[1_{\mathcal G_{n_1}}]\le e^{-20\mu}.
 \tag{19}\label{eq19}
\] This is \nolinkurl{Auxiliary.Witness.Day.Rates.Spectral.Horizon.failure}, including the actual restricted averaging law. The numerical checks in \nolinkurl{Horizon.trajectory} also give the schedule required by \nolinkurl{bennett_of_schedules}. We describe the remaining estimates in the proof of \eqref{eq19}.

At a renewal from a previous horizon \(n_0\) use temporarily \(r=r_{n_0}\) and \(\mu=\mu_{n_0}\). On \(o\le i\le n_0\) use \[
 k=q=\lceil 2\lambda/\mu\rceil,\quad m=2k,\quad g=r/(2\lambda),
 \quad \delta=\exp(-\mu/(10^6 m)),\quad b_*=\exp(-e^{-75\mu}).
\] Here the interpolation exponent is \(q+2\). The conditions \eqref{eq18} give \(10^7\sigma(k+2)^2\le\mu\), using \(k\mu\le3\lambda\). In particular \(4+4g\le mg\), \((m+1)^2(1+3m)(6m+6)^m\le e^{100\mu}\) and \(N^{1/(q+2)}\le e^\mu\). With \(\xi=e^{-5\sigma}\) and \(v=\lceil10\lambda\rceil\) the inequalities \[
 8^q\delta^2\le\xi^{q+2},\qquad
 3N^{1/(q+2)}\le2^v\xi,\qquad
 (4+v)\xi\le1/\mu
\] follow. See \nolinkurl{Spectral.Parameters.order}, \nolinkurl{levels} and \nolinkurl{mixing}.

Use degree normalizer \(d_i=3i e^{-3\tau_i}\). As \(i\ge\sqrt N\) and \(a\le e^{-100\mu}\), the graph row bounds follow with lower and upper multiples \(b_*,2\). Put \(\nu=-\log N+a+12m n_0/N\) and use the cumulative protected error \(\varepsilon\) with \(4m\) labels. The trace upper bound in \eqref{eq4a}, divided by \(d_i^m\), is exactly \[
 \exp(\varepsilon+m(\nu+\log N))
 (1+i\exp(\nu+2\tau_i))^{2m}
 \left(1+\frac{(m+1)^2(1+3m)(6m+6)^m e^{-g\log N}}{3^m}\right).
\] The previously proved orbit estimates bound this by \(\exp(e^{-70\mu})\). Since \(1-b_*^m\le e^{-74\mu}\), subtracting \(b_*^m(1-p)\) and dividing by \(\delta^m\) gives a price at most \(\exp(-20\mu+\mu/10^5)\) for \(0\le p\le e^{-20\mu}\). The loss in the principal subtraction is important when this price enters many renewals. See \nolinkurl{Spectral.Window.trace_price}.

Use fast drift coefficient \(200/\sqrt N\) and additional slow coefficient \(24\mu/\sqrt N\). Indeed \(i/\sqrt N\le n_0/\sqrt N\le\mu\), while the centered row bound has relative factor at most \(1/\mu\). The ordinary two-vector bound, including the initial error and accumulated noise, is at most \(e^{-r/10}\) by \nolinkurl{Spectral.Base.estimate}. The additional weighted trace contribution is at most \(48\mu^2\exp(-20\mu+\mu/10^5)\), where \(48\mu^2\le e^{\mu/10^5}\). Thus all prices including those of the next interval fit in \(e^{-20\mu'}\) if \(\mu'\le9999\mu/10000\). See \nolinkurl{Spectral.Base.paid}.

The iteration uses strong induction on the desired horizon \(n_1\). The initial range was treated above. Otherwise choose \(n_0<n_1\) immediately before \(r_i\) first falls below \(1.0002r_{n_1}\). One step decreases \(r_i\) by at most \(3\) since \(n_1\le N\). Hence \[
 1.0002\, r_{n_1}\le r_{n_0}\le1.0003\, r_{n_1}.
\] In particular \(n_0>o\), the price condition holds, and the extension amplification sum is at most \(r_{n_1}/50\). The bound \(n_1/\sqrt N\le\sqrt\lambda\le R/5000\) follows from \eqref{eq18}. Induction gives \eqref{eq19}.

\subsection{The residual parameters at the cutoff}\label{the-residual-parameters-at-the-cutoff}

Continue to write \(r=r_j=\lambda-3\tau_j\), \(\mu=r/5000\). For the last horizon impose in addition \[
 \sigma\ge10^{80},\qquad 10^{70}\sigma r\le\lambda. \tag{20}\label{eq20}
\] Set \(p=e^{-3\tau_j}\), \(d=3jp\), \(\rho=N/(6j^2)\), \(Z=3\log(1+d)/2\), \(E=2d\), \(D=4d^2/\lambda\), \(\gamma=1/\mu\), \(\eta=e^{-80\mu}\), \(\alpha=e^{-70\mu}\) and \(\epsilon=e^{-20\mu}\). The symbols in this paragraph denote the numerical inputs of \nolinkurl{FinalScale}. From \(j^2=2N(\lambda-r)/3\) one obtains \(\sqrt N\le j\), \(\rho\le1/\lambda\), \(d^2\rho=3e^{2r}/2\), \(e^r\le d\le e^{r+2\sigma}\) and \(Z+1\le4r\). The graph and triple errors, including the correction for multiple witnesses, fit inside the tolerances given by \(\eta\). These are the inequalities \nolinkurl{Endpoint.Last.graph} and \nolinkurl{Endpoint.Last.triple}.

With the same moment order as in the last renewal, the exceptional price is at most \(\exp(-20\mu+\mu/10^5)\). In the grid comparison use \(M=4N^2\). Put \[
 R_* = E(2/d)+4(Z+1)d^{-2}(D/2)+2\alpha,\qquad
 S_*' = 3\gamma+3(Z+1)d^{-2}D.
\] Then \(R_*\le10\), \(e^{2+R_*}\le10^{10}\) and \(S_*'\le10^{-20}\). In particular \(3e^{2+R_*}S_*'Z\le\mu\). Combining this with \(N^{1/(q+2)}\le e^\mu\) yields the required stability bound even with the additive one in the norm conversion.

Choose \(C=2e^{2+R_*}\), \(a_*=10^{25}\) and depth \(k_*=\lceil10^{30}r\rceil\). Since \(d\beta=d/M+\log(1+d)\le3r\), one has \(D\beta\le d\) and \[
 8C^2(E+D\beta)\le(a_*+1)d,\qquad
 2^{-k_*}(1+d)^{a_*+2}\le 1/(16d).
\] The latter follows already from \(1/2\le e^{-1/2}\). The theorem \nolinkurl{Endpoint.Last.final} combines all these estimates into a single finite certificate under \eqref{eq18} and \eqref{eq20}.

\clearpage\subsection{Cost of the finite return count}\label{cost-of-the-finite-return-count}

Let \(l=2k_*+3\), \(H=3(l+1)\) and \(B_0=e^{2\sigma}\). Then \(2H\le10^{33}r\) and \(2H\sigma\le10^{-30}\lambda\). The protected-label estimates apply at orders \(8\) and \(2H\): the cumulative orbit error is at most one, and the one-label inflation exponent \(\nu\) at either order is at most \(-2\lambda+1\). Since \(j\le e^{\lambda+\sigma}\), we have \(je^{\nu+3\tau_j}\le1\), \(je^\nu\le B_0/\sqrt N\) and \(p/d=1/(3j)\le B_0/\sqrt N\). These are the cylinder inequalities of \nolinkurl{Endpoint.Last.cylinder}.

The three nonconstant terms of \eqref{eq14} have exponents at most \(2\lambda-4\tau_j+O(1)\), \(2\lambda-5\tau_j+O(1)\) and \(4\lambda-10\tau_j+O(1)\). Thus the price of anomalous rows is at most \(e^{0.7\lambda}\). For the return counts \eqref{eq17} use \(4C^2(1+\beta d)\le e^{6\sigma}\). The factor raised to \(l+1\) is at most \(e^{13\sigma}\), and that raised to \(H\) is at most \(e^{9\sigma}\). Including the orbit error and the prefactor \(H+1\), \nolinkurl{Generate.batchRate} is at most \(e^{0.01\lambda}\). It follows that the full \nolinkurl{Walk.allowance}, with the factor \(l(1+2(a_*+1))^l\), is at most \(e^{0.75\lambda}\).

For the remaining factors, \((1+d)^3d^4\le e^{15r}\) implies \nolinkurl{Walk.rate} is at most \(e^{0.01\lambda}\). The lower bound for the number available is at least \(e^\lambda\). Hence the normalized multiplier \((1+d)^3(1+a_*+1)^{k_*}/Q_{\min}\) is at most \(e^{-0.9\lambda}\). Combining the estimates shows that the scalar cost in \eqref{eq17} is at most \(1/(16d)\). All constants in this calculation are checked by \nolinkurl{Endpoint.Last.total}.

\subsection{Passing to the original limit}\label{passing-to-the-original-limit}

We now choose the gap for the finite proof. It is larger than the gap in Section~5. Set \[
 \lambda=\tfrac12\log(2n),\quad \sigma=\log\lambda,\quad
 R=\lambda/\sigma^2,\quad j=I(R),\quad r=\lambda-3j^2/(2N).
\] Then \(\sigma\to\infty\) and \(\lambda/\sigma^7\to\infty\). In particular \(\lambda\ge10^{30}\sigma^7\) eventually, which gives \eqref{eq18} after multiplying out the denominators. The floor gives \(R\le r\le R+5\): before rounding the square of the time index is \(2N(\lambda-R)/3\), and rounding down reduces this by at most \(2j+1\le2N+1\). Hence \(r\le2R\) and \eqref{eq20} holds eventually. In fact \(\log(1+d)\le r+2\sigma+1\le 2R\). As \(R/\log n\to0\) and \(\mu=r/5000\to\infty\), the cutoff has the required normalized limit, and both \(e^{-20\mu}\) and \(\exp(-20\mu+\mu/10^5)\) tend to zero.

Thus \eqref{eq19} supplies the successful prefix, \nolinkurl{Last.final} controls the mixed continuation, and \nolinkurl{Last.cylinder} and \nolinkurl{Last.total} pay for all exceptional rows and returns. Applying \nolinkurl{bennett_of_schedules} yields the claimed convergence for every fixed positive tolerance. All choices depend only on the group size. No estimate on a random input is left as a hypothesis of the final theorem.

\clearpage
\section{Lean statements and verification}\label{scope-and-reproducibility}

The formal result is \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L512}{\nolinkurl{Response.SumFree.Bennett}}. The theorem \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L9619}{\nolinkurl{Response.SumFree.bennett}} proves it without hypotheses. The index \(k\) runs through the natural numbers and \(n=k+1\). The event uses the weak inequality at the prescribed positive tolerance, as in Theorem~\ref{th:main}.

\lead{The probability space.}
\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L33}{\nolinkurl{Legal}} forbids every sum of two selected elements from belonging to the selected set, including a sum of equal terms. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L83}{\nolinkurl{transition}} gives the exact conflict update. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L94}{\nolinkurl{step}} averages the payoff over all available residues and keeps a terminal state fixed. Iterating this average for \(2n\) transitions suffices, since every nonabsorbing step selects a fresh element. This is the law used by \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L144}{\nolinkurl{terminalProb}}.

\lead{What the implementation proves.}
The formal proof uses the finite inequalities in Appendices~A--C. It works directly with a finite grid of priorities and the return count in \eqref{eq17}. The scalar bounds in \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L2611}{\nolinkurl{MixedFlow}} assume a solution of the continuous equation, and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L2577}{\nolinkurl{certificate_exponent}} takes dimension bounds as input. Neither is a formalization of the entire continuous tree argument or the direct case analysis in Section~8. The theorem does not require either of those arguments as a hypothesis.

\begingroup
\small
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular}{@{}p{.235\linewidth}p{.73\linewidth}@{}}
\toprule
Part of proof & Selected declarations at the pinned revision\\
\midrule
Prescribed residues & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L8924}{\nolinkurl{OrbitGuard.probability}} sums choice times. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L9302}{\nolinkurl{orbitGuard_of_rows}} supplies the hazard.\\
Drift in \eqref{eq2} & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L835}{\nolinkurl{d2_drift}} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L846}{\nolinkurl{d3_drift}} use ordered pairs, so the inside count is twice its unordered value.\\
Averaging & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L11847}{\nolinkurl{OrbitGuard.moment}} proves \eqref{eq4a}. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L9917}{\nolinkurl{trace_contraction}} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L13194}{\nolinkurl{ordinary_maximal}} control the stopped coordinates.\\
Finite priorities & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L2075}{\nolinkurl{priority_law}}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L3816}{\nolinkurl{adaptive_certificate}} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L4104}{\nolinkurl{grid_coupling}} relate the search to uniform choices.\\
Repeated reads & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L1754}{\nolinkurl{Walk.local_bound}} reduces pairs to returns. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L4212}{\nolinkurl{Walk.Generate.compress}} bounds free choices.\\
Closing the estimates & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L8285}{\nolinkurl{Horizon.failure}} gives \eqref{eq19}. \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L8988}{\nolinkurl{Last.final}}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L9098}{\nolinkurl{Last.cylinder}} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L9374}{\nolinkurl{Last.total}} supply the finite continuation estimates.\\
Limit & \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L9555}{\nolinkurl{Sequence.terminal}} supplies the parameters used by \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L5849}{\nolinkurl{bennett_of_schedules}}. The final theorem discharges all of its assumptions.\\
\bottomrule
\end{tabular}
\endgroup

\lead{Source.} The links above point to \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree/Core.lean\#L1}{\nolinkurl{Core.lean}} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/Response/SumFree.lean\#L1}{\nolinkurl{SumFree.lean}} in the same \href{https://github.com/ChanTinPing/QRS/tree/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3}{public revision}. The former defines the process and proves the conditional reductions. The latter completes the finite bounds and the limit.

\clearpage
\subsection{Checking the theorem}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/VERIFICATION.md\#greedy-processes}{project verification record} reports that the theorem depends on \nolinkurl{propext}, \nolinkurl{Classical.choice} and \nolinkurl{Quot.sound}. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/lean-toolchain}{toolchain} specifies Lean~4.34.1, and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.34.1/lakefile.toml}{Lake configuration} pins Mathlib. From a checkout of the linked revision, the following commands build the module and inspect the statement and dependencies in a fresh import.
\begin{verbatim}
cd lean/lean-4.34.1
lake update
lake exe cache get
lake build Response.SumFree
lake env lean -DwarningAsError=true --stdin <<LEAN
import Response.SumFree
#print Response.SumFree.Bennett
#check Response.SumFree.bennett
#print axioms Response.SumFree.bennett
LEAN
\end{verbatim}

\phantomsection\label{refs}
\end{document}